\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{iftex}

\usepackage{amsmath,amsthm,amssymb}
\usepackage{lmodern}
\usepackage{microtype,booktabs,graphicx,tikz,titlesec,fancyhdr}
\usetikzlibrary{arrows.meta,calc}
\usepackage[left=28mm,right=28mm,top=27mm,bottom=26mm,headheight=24pt,headsep=8mm,footskip=12mm]{geometry}
\colorlet{ink}{black}
\colorlet{sea}{black!75}
\definecolor{rust}{HTML}{233F62}
\colorlet{steel}{black!68}
\colorlet{hair}{black!36}
\usepackage[unicode,hidelinks,
 pdftitle={Proofs of Erdos Problem \#982 and the Fishburn Conjecture for Sufficiently Large Convex Polygons},
 pdfsubject={Fishburn's sum conjecture and Erdos problem 982 for sufficiently large orders (integrated research draft)},
 pdfauthor={},bookmarksnumbered=true]{hyperref}
\ifPDFTeX
\input{glyphtounicode}
\pdftrailerid{}
\fi
\allowdisplaybreaks[1]
\titleformat{\section}[block]{\normalfont\large\scshape\filcenter}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection.}{.45em}{}
\titleformat{\paragraph}[runin]{\normalfont\itshape}{}{0pt}{}
\titlespacing*{\section}{0pt}{18pt plus 4pt minus 3pt}{10pt}
\titlespacing*{\subsection}{0pt}{14pt plus 3pt minus 2pt}{6pt}
\titlespacing*{\paragraph}{0pt}{8pt plus 2pt minus 1pt}{.55em}
\newtheoremstyle{result}{9pt}{8pt}{\itshape}{}{\bfseries}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\smallcapline}[2]{\par\smallskip\noindent\begin{minipage}{\linewidth}
 \normalfont\small{\scshape #1}\enspace #2
 \end{minipage}\par\smallskip}
\newcommand{\modelpic}[3]{%
\begin{tikzpicture}[x=1.61cm,y=1.61cm,line cap=round,line join=round]
\pgfmathtruncatemacro{\last}{#1-1}
\pgfmathtruncatemacro{\faridx}{floor(#1/2)}
\pgfmathsetmacro{\rr}{#2}
\draw[hair,thin] (0,0) circle[radius=1];
\ifnum#1>7 \draw[hair,thin,densely dotted] (0,0) circle[radius=\rr];\fi
\foreach \j in {0,...,\last}{
 \pgfmathsetmacro{\rad}{mod(\j+#3,2)==1 ? \rr : 1}
 \coordinate (P\j) at ({90+360*\j/#1}:\rad);
}
\fill[white] (P0) foreach \j in {1,...,\last}{--(P\j)} -- cycle;
\draw[ink,line width=.45pt] (P0) foreach \j in {1,...,\last}{--(P\j)} -- cycle;
\ifnum#1>7
 \pgfmathtruncatemacro{\leftidx}{\faridx-1}
 \pgfmathtruncatemacro{\rightidx}{\faridx+1}
 \draw[rust,line width=1pt] (P\leftidx)--(P0)--(P\rightidx) (P0)--(P\faridx);
\else
 \draw[rust,line width=1pt] (P3)--(P0)--(P4);
\fi
\foreach \j in {0,...,\last}{
 \pgfmathtruncatemacro{\oddpos}{mod(\j+#3,2)}
 \ifnum#1=7 \fill[ink] (P\j) circle[radius=2pt];\else
 \ifnum\oddpos=1 \filldraw[draw=sea,fill=white,line width=1pt] (P\j) circle[radius=2.1pt];
 \else \fill[ink] (P\j) circle[radius=2.1pt];\fi\fi
}
\filldraw[fill=rust,draw=white,thick] (P0) circle[radius=3.1pt];
\end{tikzpicture}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{13.5}{17}\selectfont\bfseries Proofs of Erd\H{o}s Problem \#982 and the Fishburn Conjecture\\
for Sufficiently Large Convex Polygons\par}
\vspace{5pt}
{\small 24 December 2026\enspace $\cdot$\enspace Research draft\par}
\end{center}
\vspace{5pt}
\begingroup
\small\leftskip=2.2em\rightskip=2.2em\parfillskip=0pt plus 1fil
\noindent\textsc{Abstract.}\enspace
For a vertex $p$ of a strictly convex planar $n$-gon, let $D_p$ be the number of distinct positive
distances from $p$ to the other vertices. We present a proposed proof that, for all sufficiently
large $n$,
\[
             \sum_p D_p \ \ge\ \binom n2 ,
       \qquad \max_p D_p \ \ge\ \lfloor n/2\rfloor .
\]
The second bound holds at a positive fraction of the vertices. Appendix~\ref{sec:pairs}
also controls the number of isosceles triangles at those pins. We count both
repeated entries and their witnesses. If every circle contains $o(n)$ vertices, the two counts give a
lower bound of $(43/85-o(1))n^2$ for the sum. Near equality, almost all vertices lie on one or two
circles.

Reflections then recover an exact angular grid up to $o(n)$ insertions and deletions. We bound the
excess over $\binom n2$ in terms of the number of these changes, detecting even a single missing
vertex. The proposed equality cases are regular polygons in odd order and alternating concentric
polygons with a prescribed radius ratio in even order. The proofs here are asymptotic. Separate computations suggest provisional thresholds for both inequalities (pp.~\pageref{sec:I}, \pageref{sec:closing}).
\par
\endgroup

\pdfbookmark[1]{Contents}{outline}
\begin{center}\scshape Contents\end{center}
\newcommand{\entry}[3]{\noindent\hyperref[#3]{\makebox[1.6em][l]{#1}#2}\hfill\pageref{#3}\par}
\begingroup\small\setlength{\parskip}{0pt}\setlength{\baselineskip}{11pt}
\leftskip=2.2em\rightskip=2.2em
\entry{1}{The sum bound and its equality cases}{sec:start}
\entry{2}{A gain in the absence of a large circle}{sec:gain}
\entry{3}{Concentration on one or two circles}{sec:con}
\entry{4}{Recovering an exact angular grid}{sec:grid}
\entry{5}{Exact counts and the cost of edits}{sec:edits}
\entry{6}{Many vertices with distinct distances}{sec:many}
\vspace{2pt}
\entry{A}{Angles and algebraic curves}{sec:A}
\entry{B}{Factorization and four moving centers}{sec:B}
\entry{C}{Real order, four rows and long blocks}{sec:C}
\entry{D}{Separating circular targets}{sec:D}
\entry{E}{Reproducing the extremal counts}{sec:E}
\entry{F}{Isosceles pairs at many vertices}{sec:pairs}
\entry{G}{Restrictions on a possible counterexample}{sec:G}
\entry{H}{Finite stability and reconstruction}{sec:H}
\entry{I}{A conditional estimate for Fishburn's sum}{sec:I}
\entry{}{References}{sec:refs}
\entry{}{Open problems and research disclosures}{sec:closing}
\endgroup

\section{The sum bound and its equality cases}\label{sec:start}
Let $V$ be a set of $n\ge3$ distinct extreme points of its convex hull in the real Euclidean plane.
No three are collinear. We impose no restriction on cocircularities. Write
\[
 D_p(Y)=\#\{|p-y|:y\in Y\setminus\{p\}\},\qquad D_p=D_p(V),\qquad
 \Delta(V)=\sum_{p\in V}D_p-\binom n2 .
\]
A row means all distances from one pin $p$. A class consists of the targets at one positive distance
in that row. The same length contributes separately in different rows.

Fishburn \cite{fish} asked for the sum bound. For the single-pin problem \cite{erdos},
Nivasch et al.\ \cite{nppz} count isosceles triangles. Wu and Peng obtain a sum of at least
$n^2/2$ for rational planar sets with no three collinear \cite{wp}, and a pin with
$n-o(n)$ distances on any fixed noncircular strictly convex analytic oval \cite{oval}.
Over the reals, regular odd polygons attain $\binom n2$.

\clearpage
\begin{thm}\label{main}
There is an absolute $n_0$ such that $\Delta(V)\ge0$ whenever $n\ge n_0$. Up to similarity the
following list gives equality. Put $c=\cos(2\pi/n)$ and place consecutive vertices at angular
intervals $2\pi/n$ about the origin.
\begin{center}
\normalfont\renewcommand{\arraystretch}{1.26}\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Order & Radii in cyclic order & Inner radius\\ \midrule
Odd & All $1$ & ---\\
$0\bmod 4$ & Alternating $1,r$ & $(c+\sqrt{c^2+3})/3$\\
$2\bmod 4$ & Alternating $1,r$ & $\sqrt{2+2c}-1$\\ \bottomrule
\end{tabular*}
\end{center}
\end{thm}
\smallskip
\noindent\begin{minipage}{.333\linewidth}\centering
\modelpic{7}{1}{0}\\[4pt]$n=7$\end{minipage}%
\begin{minipage}{.333\linewidth}\centering
\modelpic{8}{(cos(45)+sqrt(cos(45)^2+3))/3}{1}\\[4pt]$n=8$\end{minipage}%
\begin{minipage}{.333\linewidth}\centering
\modelpic{10}{sqrt(2+2*cos(36))-1}{0}\\[4pt]$n=10$\end{minipage}
\par\vspace{3mm}
\smallcapline{Equality models.}{The highlighted chords have equal length within each polygon. The two
even examples illustrate the terminal tie from an inner pin and an outer pin, respectively. Open
markers denote other inner vertices.}
\medskip
\begin{cor}[Erd\H{o}s problem 982]\label{pinned}
For the same range of $n$, some vertex determines at least $\lfloor n/2\rfloor$ distinct distances.
\end{cor}
\begin{proof}
By Theorem~\ref{main} the mean is at least $(n-1)/2$. Since the maximum is an integer, it is at least
$\lceil(n-1)/2\rceil=\lfloor n/2\rfloor$. Regular polygons attain this value.
\end{proof}

\subsection{Counting repeated lengths}
A repeated distance class of size $j$ costs $j-1$ distinct distances relative to a row with no
repetitions. For each class with $j\ge2$ we count two things. First count the $j$ \emph{partnered
entries} $(p,z)$ for which some $x\ne z$ satisfies $|p-x|=|p-z|>0$. Then count the $j(j-1)$ ordered
triples $(p,z,x)$, retaining every witness $x$. A large class contributes very differently to the two
totals.

For example, a class of four has the same cost as three disjoint pairs. The former contributes four
entries and twelve triples, the latter six entries and six triples. We will use convex order to limit
the number of entries and perpendicular bisectors to limit the number of triples.
Section~\ref{sec:gain} shows why these bounds together force a circle containing a positive fraction
of the vertices near equality.

\vfill
\begingroup\footnotesize
\noindent\rule{.22\linewidth}{.35pt}\par\smallskip
\noindent\textit{Keywords.} Pinned distances, convex position, incidence geometry, stability.\par
\noindent\textit{MSC 2020.} 52C10, 52A10, 05D99.\par
\smallskip
{\noindent\textit{Status.} The proposed proof applies only to sufficiently large orders and awaits independent expert review.\par}
\endgroup
\clearpage
\subsection*{Reading the proof}
The exact counting argument can be read first. Section~5 starts with a regular or alternating grid
and asks what happens when even one vertex is removed or inserted. Sections~2--4 explain why such a
grid is available in a hypothetical sequence of exceptions.

\paragraph{Where the geometric restrictions enter.}
In Section~2 there are two different obstacles to counting repetitions. Many targets may lie on
algebraic curves, where the same relation can recur in many rows. Appendix~A bounds how often a curve
can recur, and Appendix~C.1 forces recurrence if there are too many triples. On the remaining
vertices a single entry may have many partners. Appendices~B and~C.2--C.3 control the entries
themselves, with no restriction on where a partner lies.

\paragraph{Where the argument becomes exact.}
Appendix~D allows counts from separate circles to be added up to a small error. Section~4 then uses
four consecutive points on the second circle to turn approximate agreement of centers into equality.
The bounds in Section~5 retain their sign even when the number of edits stays bounded.
All asymptotics refer to sequences with $n\to\infty$. Bounded complexity means bounded ambient
dimension and uniformly bounded numbers and degrees of defining polynomials. Constants may depend on
the specified bounds.

\section{A gain in the absence of a large circle}\label{sec:gain}
\begin{prop}\label{gain}
If the maximum number $M$ of vertices on a circle is $o(n)$, then
$\sum_p D_p\ge (43/85-o(1))n^2$.
\end{prop}
\subsection{Controlling triples with two concentrated entries}\label{sec:two}
We construct a partition $V=U\sqcup W$ such that $W$ is sparse on bounded-degree curves as required
in Appendix~C and
\begin{equation}\label{two}
 \#\{(p,z,x)\in V^3:z\ne x,\ |p-z|=|p-x|,\ 
 |\{p,z,x\}\cap U|\ge2\}=o(n^2).
\end{equation}
Fix the degree $D$ required in Appendix~C. For two irreducible target curves of degree at most
$D$, neither a line nor a circle, use the uniform analytic semialgebraic charts of
Appendix~\ref{charts}. Even for coincident curves we remove the diagonal before decomposing
the relation
\[
 |p-a(s)|=|p-b(t)|,\qquad a(s)\ne b(t).
\]
For fixed $p$ both fibers are bounded. We obtain indexed invertible branches $t=f_p(s)$.
Exceptional points, branch endpoints and constant bisectors cost $O_D(n)$ records in total
per curve pair, as shown in Appendix~\ref{charts}.

\clearpage
\paragraph{Why compare two rows?}
Fix a branch index and two distinct pins $p,q$. Write $s$ for a common input and $t,t'$ for the
outputs. Eliminating $s$ gives a curve in the output plane. Its \emph{carrier} is the irreducible
algebraic curve containing this open graph. Two paths may give the same carrier even if all four pins
differ. This is the multiplicity we must control.

\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small,line cap=round]
\node (a) at (0,0) {$a(s)$};
\node (b) at (3,.73) {$b(t)$};
\node (c) at (3,-.73) {$b(t')$};
\draw[ink,->,semithick] (a) -- node[above,sloped] {$f_p$} (b);
\draw[ink,->,semithick] (a) -- node[below,sloped] {$f_q$} (c);
\draw[rust,->,thick] (b) -- node[right=2pt] {$f_q\circ f_p^{-1}$} (c);
\draw[hair] (6,-1)--(6,1);
\begin{scope}[shift={(7,-.9)}]
\draw[steel,->] (0,0)--(3.35,0) node[right] {$t$};
\draw[steel,->] (0,0)--(0,2.04) node[above] {$t'$};
\draw[rust,thick,domain=.16:2.94,smooth] plot(\x,{.22+.15*\x+.13*\x*\x});
\foreach \u in {.38,1.1,1.63,2.13,2.58}{\fill[ink] (\u,{.22+.15*\u+.13*\u*\u}) circle[radius=2pt];}
\node[rust] at (1.25,1.32) {$H$};
\end{scope}
\end{tikzpicture}
\end{center}
\smallcapline{Figure 1.}{Each shared input supplies one point of $H$. The drawing represents a single
branch. The algebraic curve can continue beyond the interval of common inputs.}

By Lemma~\ref{carrier}, for fixed $H$ the first pins lie on an algebraic curve of degree
at most $D_0(D)$ and each has boundedly many second pins. Take $D_0\ge D$. This bound is
independent of the finite vertex set. We can therefore choose the following thresholds.

To see why two degree bounds occur, consider a carrier produced by many pin pairs. Its
first pins lie on a curve of degree at most $D_0$, even though both original target
curves have degree at most $D$. We first count triples with a pin on such a heavily
occupied curve. For the remaining pins we can bound directly how often a carrier recurs.
We need uniform control of $D_0$ before either count.

\paragraph{Two thresholds.}
Let $\eta_0>0$ be the saving from Proposition~\ref{free} at degree $D_0$ (one pin curve and one
target curve). Choose $0<\alpha<\min(1/8,\eta_0/4)$ and put
\[
 \beta=\max(n^{-\alpha},2M/n),\qquad \xi=\beta^{1/100}.
\]
Define $U_0$ by taking all vertices on irreducible curves of degree $\le D_0$ containing at least
$\beta n$ vertices. Define $U$ similarly with $D,\xi n$. Neither list contains lines or circles,
$U\subset U_0$, and $W=V\setminus U$ meets the sparsity requirement.
\clearpage
The two lists have sizes $O_{D_0}(1/\beta)$ and $O_D(1/\xi)$. Indeed, for $l$ curves of the
first list let $r_v$ count those through $v$ and set $J=\sum_v r_v\ge l\beta n$. Then
\[
 J^2\le n\sum_v r_v^2=nJ+2n\sum_v\binom{r_v}2
       \le nJ+O_{D_0}(nl^2).
\]
The last bound counts pairwise intersections by B\'ezout. Since $\beta^2n\to\infty$, the
error is $o(J^2)$. The second list is similar. Proposition~\ref{free} thus bounds triples
with the pin and a target in $U_0$ by $O_{D_0}(n^{2-\eta_0}\beta^{-2})$.

\paragraph{From records to rows.}
It remains to count pins outside $U_0$ with both targets in $U$. Fix an ordered curve pair,
a chart pair and a branch index. Let $L$ count the surviving records, each with two
distinct targets. If $L=0$ there is nothing to bound. Otherwise put $d=L/(2n^2)$.
The branch is a partial injection in each row, so $L\le n^2$ and $0<d\le1/2$.
Rows with fewer than $dn$ records contribute at most $dn^2$. The others contribute at least
$dn^2$, hence number at least $dn$. Their target list, the union of the two sampled target
sets, has size at most $n$. Every distance class on it has size $O_D(1)$ by B\'ezout.

For $h$ selected rows let $I(p,q,r,s)$ count the grid points shared by the paths through $(p,q)$ and
$(r,s)$, as in Appendix~C.1. Each path counts a grid point at most once by injectivity. For distinct
carriers, B\'ezout gives $I\le B_D$ for a fixed constant $B_D$. Each of at most $h^2$ first paths has
$O_D(\beta n)$ partners on its carrier. Indeed each irreducible component of the first-pin locus
contains fewer than $\beta n$ pins outside $U_0$, and the second pin has bounded multiplicity. Each
such coincidence costs at most $n$. Thus
\[
 \sum_{p\ne q,\ r\ne s} I(p,q,r,s)\le B_D h^4+O_D(h^2\beta n^2).
\]
Set $\tau=d^4/(640(B_D+1))$. If $\tau n$ is at least twice the class bound,
Appendix~C.1 selects $h\gg_D d^{11}n/\log^2(2/d)$ rows, since $dn(d\tau)^2$
is a constant multiple of $d^{11}n$. When $h\ge4/d$, the lower bound for the same sum is
\[
 \frac{d^4h^4}{320\tau}=2(B_D+1)h^4 .
\]
Subtracting the contribution of distinct carriers gives $h^2\ll_D\beta n^2$. If $h<4/d$, then
$d^{12}n\ll_D\log^2(2/d)$. If the class bound fails, $d\ll_D n^{-1/4}$. Since $\log^2(2/d)\ll 1/d$
and $\beta\ge n^{-\alpha}$, all cases give $d\ll_D\beta^{1/24}$. The number of curve pairs is
$O_D(\xi^{-2})$. Including isolated records, the total in \eqref{two} is
\[
 O_{D_0}(n^{2-\eta_0}\beta^{-2}+n^2\beta^{1/24-2/100}+n\xi^{-2})=o(n^2).
\]

\clearpage
\subsection{Directions and convex order}\label{sec:normal}
Let $e_z$ be the outgoing unit edge in counterclockwise order and $\nu_z$ its left normal.
Fix $0<\theta<\pi/10$. We claim that all but $o(n^2)$ partnered entries $(p,z)\in W\times W$
satisfy
\begin{equation}\label{normal}
 \angle(p-z,\nu_z)<\theta .
\end{equation}

\paragraph{Selecting two arcs.}
Suppose at least $\delta n^2$ entries violate \eqref{normal} along a subsequence, for fixed
$\delta>0$. Partition directions into half-open bins of width at most $\theta/10$.
Cut the cyclic vertex order into $b$ consecutive parts of size at most $\lceil n/b\rceil$.
For each $z$ discard pins in its own part or in a part meeting more than one direction bin
as seen from $z$. The rays from $z$ to successive vertices turn monotonically through at
most $\pi$, so only $O_\theta(1)$ parts are discarded per $z$. Choose $b$ fixed and large
enough that no fewer than half the exceptions survive.

Fix the two distinct parts and bins $I,J$ for $e_z,p-z$, respectively, retaining
$\Omega_{\delta,\theta}(n^2)$ exceptions by pigeonholing. Let $Z,P$ be the participating
targets and pins. For each $z\in Z$, the whole selected pin part is seen in $J$. Thus
$p-z$ has direction in $J$ for \emph{every} $(p,z)\in P\times Z$.

\paragraph{A common strict order.}
Outgoing edge directions turn monotonically once around the polygon. If the run in $I$
wraps across the cut in the target order, retain the piece with more exceptions and restrict
$P,Z$ accordingly. For $z$ preceding $z'$ in $Z$, every edge between them has direction
in $I$. The forward chord $z'-z$ does too, since it is their sum and $I$ has width less
than $\pi$.

Choose one retained exception $(p_0,z_0)$. The counterclockwise angle $\psi$ from
$e_{z_0}$ to $p_0-z_0$ lies in $[0,\pi]$ by convexity and satisfies
$|\psi-\pi/2|\ge\theta$. Every angle from $I$ to $J$ differs from $\psi$ by at most
$2\theta/10$ modulo $2\pi$. All these angles therefore stay at least $4\theta/5$ from
either zero of the cosine and have the same cosine sign. In particular the two dot products
on the right of
\[
 |p-z'|^2-|p-z|^2=-(p-z)\cdot(z'-z)-(p-z')\cdot(z'-z)
\]
have the same strict sign, independent of $p,z,z'$. Reverse the target order if necessary.
All pins now see a strictly increasing list. Along the pin arc a line changes sides at
most twice after zeros are omitted. Lemma~\ref{monotone} bounds partnered entries by
$o(n^2)$ even for partners outside $W$, a contradiction.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[font=\small,>=Stealth,line cap=round,line join=round]
\foreach \offset/\ang/\sgn in {0/57/+,6.5/123/-}{
\begin{scope}[shift={(\offset,0)}]
\fill[sea!13] (0,0)--({\ang-3}:2.8) arc[start angle=\ang-3,end angle=\ang+3,radius=2.8]--cycle;
\draw[sea] ({\ang-3}:2.8)--(0,0)--({\ang+3}:2.8);
\draw[steel,dashed] (0,0)--(0,2.97) node[above] {$\nu$};
\draw[ink,->] (-2.25,0)--(2.4,0) node[below] {$e$};
\draw[rust,thick,->] (0,0)--(\ang:2.65);
\node[rust] at (\ang:3.14) {$v$};
\draw[ink] (.76,0) arc[start angle=0,end angle=\ang,radius=.76];
\node[ink] at ({\ang/2}:1.1) {$\psi$};
\node[steel] at (0,-.63) {$\operatorname{sgn}(v\cdot e)=\sgn$};
\end{scope}}
\end{tikzpicture}
\smallcapline{Figure 2.}{The two possible signs, drawn in coordinates aligned with the
forward chord $e$. The central ray $v$ represents the reference angle $\psi$. The shaded sector allows for the variation in \emph{both} bins.
Both vectors to a pin stay on one side of $\nu$.}
\end{minipage}
\end{center}

\clearpage
\paragraph{Bounding the number of directed entries.}
For unordered pairs of distinct points in $W$ let $c_{pz}\in\{0,1,2\}$ count retained directions. A
retained entry $(p,z)$ places $p-z$ within $\theta$ of $\nu_z$. The vector $z-p$ lies in the inner
half-plane at $p$, so the two normals differ by at least $\pi/2-\theta$. If both entries are
retained, the two normals lie within $\theta$ of opposite vectors and differ by at least
$\pi-2\theta$.

Join $p,z$ if $c_{pz}>0$ and give the edge weight $c_{pz}$. For nonnegative vertex weights summing to
one, we claim
\[
 \sum_{\{p,z\}}c_{pz}a_pa_z\le 1/2 .
\]
For two nonadjacent support vertices the expression is linear in their weights when their sum is
fixed. Move their combined weight to the one of higher weighted degree. This does not decrease the
expression and reduces the support until it is a clique.

On this clique the double edges form a matching $\mathcal M$. Indeed, two double neighbors of a
vertex would have normals within $4\theta<\pi/2-\theta$ of one another and could not be joined. The
value on the clique is therefore
\[
 \frac{1-\sum_p a_p^2}{2}+\sum_{\{p,z\}\in\mathcal M}a_pa_z
 \ \le\ \frac{1-\sum_p a_p^2}{2}
        +\frac12\sum_{\{p,z\}\in\mathcal M}(a_p^2+a_z^2)\le\frac12 .
\]
Taking uniform weights on $W$ and restoring the discarded exceptions gives at most $|W|^2/2+o(n^2)$
partnered entries there. The empty set satisfies this trivially.

\subsection{Combining the counts}
Write $S$ for the number of partnered entries, $T$ for ordered isosceles triples, $H$ for
nonsingleton classes, $u=|U|/n$, $w=1-u$. By \eqref{two} and the two-pin bound on any bisector,
\[
 S/n^2\le A+o(1),\quad A=2uw+w^2/2,\qquad
 T/n^2\le B+o(1),\quad B=2(1-u^2).
\]
For $S$, the bound allows both cross directions in full. For $T$ it removes pairs of targets in $U$
and uses at most two pins on each remaining perpendicular bisector. Summing only over classes of size
$j\ge2$ gives
\[
 S=\sum j,\qquad T+S=\sum j^2,\qquad S^2\le H(T+S).
\]
The loss is therefore bounded by
\begin{equation}\label{loss}
 n(n-1)-\sum_p D_p=S-H\le\frac{ST}{S+T},
\end{equation}
with value zero at the origin. The right side is increasing in each variable. Now $A=1/2+u-3u^2/2$
has its maximum at $1/3$, whereas $B$ decreases. The table gives upper bounds. The larger loss
fraction leaves $1-42/85=43/85$, proving Proposition~\ref{gain}.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{.91\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Range & $A$ & $B$ & $AB/(A+B)$\\
\midrule
$0\le u\le 1/4$ & $21/32$ & $2$ & $42/85$\\
$1/4\le u\le1$ & $2/3$ & $15/8$ & $30/61$\\
\bottomrule
\end{tabular*}
\end{center}

\clearpage
\section{Concentration on one or two circles}\label{sec:con}
\begin{prop}\label{circles}
We have $\sum D_p\ge(1/2-o(1))n^2$. If $\sum D_p\le(1/2+o(1))n^2$, then along a subsequence one
circle contains $n-o(n)$ points or two circles each contain $n/2+o(n)$ points.
\end{prop}
\begin{proof}
Proposition~\ref{separation} bounds the number of on-circle entries with an off-circle partner by
$O(n^{2-\eta})$, $\eta=1/40970$, uniformly in the circle. Off-circle includes points in the open
disk. Fix $0<\alpha<\eta$. Repeatedly remove all remaining points of a circle with at least
$n^{1-\alpha}$ remaining vertices. Obtain disjoint groups $C_i$ of sizes $s_i n$,
$i\le q\le n^\alpha$, and a remainder $R$ of size $tn$. Count targets by group in every row. In a
fixed row, a length present in $j$ groups is counted $j$ times and must lose $j-1$ copies. Order the
circular groups by removal time, putting $R$ last, and charge one copy to each of the first $j-1$
groups containing it. Every charged entry has a witness among the later targets, all off its circle
by construction. Applying Proposition~\ref{separation} once per circle costs $O(qn^{2-\eta})=o(n^2)$
in total. This works even for intersecting circles.

\paragraph{Within a circle.}
Within $C_i$ the loss divided by $n^2$ is at most $\min(s_i/2,s_i^2)$ up to errors summing to $o(1)$.
A noncentral pin sees at most two targets per class, with at most $s_i n$ additional cost for the
center. Counting by classes gives at most $s_i n^2/2+O(s_i n)$ lost values. Counting by pairs instead
gives at most $2\binom{s_i n}2$, since a pair has at most two pins and a class of size $j$ loses at
most $\binom j2$ values. We take the better estimate separately for each circle.

\paragraph{The residual set.}
Let $S_R,T_R$ count partnered entries and triples using all pins but only targets in $R$,
including the witness. Always $T_R\le 2|R|^2$ by the bisector bound. Pass to a subsequence
on which $t$ converges. If its limit is positive, every circle contains at most
$n^{1-\alpha}=o(|R|)$ residual points. The proof of Proposition~\ref{gain} gives at most
$(2/3+o(1))|R|^2$ partnered entries with pins in $R$. Each of the $n-|R|$ other pins
contributes at most $|R|$ entries to $S_R$. Thus
\[
 S_R/n^2\le (2/3)t^2+(1-t)t+o(1)=t-t^2/3+o(1).
\]
If $t\to0$, use only $S_R\le n|R|$. The same displayed bound follows since $t^2/3=o(1)$,
even if all of $R$ lies on a circle. By \eqref{loss} the loss fraction for $R$ is at most
$F(t)+o(1)$, where $F(t)=2t^2(1-t/3)/(1+5t/3)$. The total loss fraction is bounded by
\[
 F(t)+(1-t)/2-\sum_i s_i(1/2-s_i)_++o(1).
\]
\paragraph{Excluding intermediate proportions.}
First consider a limit strictly between zero and one.
For $0<t\le1/2$, $t/2-F(t)=t(1-t)(3-4t)/(6+10t)>0$. For $1/2\le t<1$, use $\sum s_i^2\le(1-t)^2$ and
\[
 1/2-(1-t)^2-F(t)=(1-t)(6t^2+4t-3)/(6+10t)>0.
\]
When $t\to0$ the displayed loss bound is at most $1/2+o(1)$. If $t\to1$, apply Proposition~\ref{gain}
inside $R$, as all other entries cost $o(n^2)$. Taking convergent subsequences proves the bound and
forces $t=o(1)$ near equality, with $\sum_i s_i(1/2-s_i)_+=o(1)$. Each $s_i<1/3$ contributes at least
$s_i/6$ to this sum, so all such groups together have $o(n)$ vertices. Every remaining group has
$s_i\ge1/2-o(1)$. Since their proportions sum to $1-o(1)$, there is either one group of proportion
$1-o(1)$ or a pair with both proportions $1/2+o(1)$.
\end{proof}

\clearpage
\section{Recovering an exact angular grid}\label{sec:grid}
\begin{prop}\label{grid}
Under the near-equality hypothesis of Proposition~\ref{circles}, along a subsequence there is a model
$G$ with $|G\triangle V|=o(n)$. It is regular or has even order $N$ with alternating radii $1,r$ at
angular steps $\theta=2\pi/N$ after normalization, where $\cos\theta<r<1$.
\end{prop}
\paragraph{Reflections.}
Keep the principal groups and omit from the pins at most two circle centers, leaving $P$. Write
$b_{pi}=|C_i|-\mathbf1_{p\in C_i}$ and let $l_{pi}$ count singleton classes in that group. The count
in the group is exactly $(b_{pi}+l_{pi})/2$. Thus
\[
 \sum_p D_p\ge n^2/2+\tfrac12\sum_{p\in P,i}l_{pi}-o(n^2).
\]
Here omitting the centers and the $o(n)$ nonprincipal targets costs $o(n^2)$ entries. Cross-group
identifications cost another $o(n^2)$ by Proposition~\ref{separation}. It follows that
$\sum l_{pi}=o(n^2)$. With $\eps=\sqrt{\sum l_{pi}/n^2}+n^{-1/2}$, all but $o(n)$ pins satisfy
$l_{pi}\le\eps n$ simultaneously. For a principal circle write $E$ for its group of angles and $\phi$
for the direction to a good pin from the center, where a good pin satisfies all the preceding
singleton bounds. Each paired class is reflected in this diameter. Reinserting the pin when necessary
adds a fixed point. Hence $|E\triangle(2\phi-E)|\le2\eps n$.

\paragraph{Rotations.}
There are $\Omega(n)$ distinct doubled directions by noncollinearity. Let $B$ be their difference set
in $\R/(2\pi\Z)$. It is symmetric and contains zero. As composing the reflections
$\theta\mapsto2\phi-\theta$ and $\theta\mapsto2\psi-\theta$ gives rotation by $2(\psi-\phi)$, the
triangle inequality for symmetric differences gives $|E\triangle(E+d)|\le4\eps n$ for $d\in B$. For
fixed $k$, each shift in $kB$ changes $E$ in at most $4k\eps n$ places. Summing $|E\cap(E+d)|$ over
all differences gives $|E|^2$, so $|kB|\le|E|+o(n)$. More explicitly, the intersection at shift $d$
has size at least $|E|-2k\eps n$, so
\[
 |kB|(|E|-2k\eps n)\le |E|^2.
\]
As at most two pins give any doubled direction, $|B|\ge(n-o(n))/2$. Thus $l=6$ gives $l|B|>2|E|$ for
all large $n$. If an element of $\langle B\rangle$ had shortest word length at least $3l$, the
partial sums at steps $0,3,\ldots,3(l-1)$ would have disjoint translates of $B$ (an intersection
shortens the path). All these translates lie in $(3l+1)B$, a contradiction. Thus $H=\langle B\rangle$
is a finite cyclic group of order $m=\Theta(n)$, $m\le|E|+o(n)$.

For coset occupancies $f_j$, average over $H$. Each ordered pair in the same coset contributes
exactly once, so
\[
 |E|-o(n)=\frac1m\sum_{d\in H}|E\cap(E+d)|=\frac1m\sum_j f_j^2.
\]
Here the first equality uses the word length bound uniformly over $H$. Since
$\min(f,m-f)\le2f(1-f/m)$, filling majority cosets and emptying the rest changes $o(n)$ points. A
nearly full coset has maximum gap at most $(o(n)+1)2\pi/m=o(1)$. These are exact angular locations.

\clearpage\paragraph{Centers.}
Normalize each principal circle separately. Its nearly full coset forces the hull to contain the
concentric disk of radius $1-o(1)$. At each retained unit point $z$, any outward unit support normal
$u$ satisfies $u\cdot z\ge1-o(1)$, so $|u-z|^2=2(1-u\cdot z)=o(1)$ uniformly. A vertex of modulus
$\ge1+\delta$ for fixed $\delta>0$ would violate support at a nearby retained direction. Thus the
hull is inside the disk of radius $1+o(1)$. Comparing diameters and disk inclusions for two circles
gives radius ratio $1+o(1)$ and normalized center separation $o(1)$. Each center is interior and each
oriented ray contains at most one vertex.

\paragraph{Two angular cosets.}
All good directions lie in the inverse image under doubling of one $H$-coset, an exact $2m$-grid.
Hence $2m\ge n-o(n)$. Every majority coset contains a good point, since it contains $\Theta(n)$
retained points. Such a coset lies entirely in the grid, because shifting an angle by a member of $H$
changes its double by a member of $H$. There are just two available cosets. For one circle, either
one or both give a regular polygon. For two circles each $m=n/2+o(n)$, since $n-o(n)\le 2m$ and
$m\le |E|+o(n)$. Each group nearly fills one coset in its own coordinates. Seen from the first
center, only $o(n)$ rays are free in the first coset. Ray uniqueness forces the second group to fill
the other coset up to $o(n)$ edits.
\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=1.43cm,y=1.43cm,font=\small]
\foreach \off/\k in {0/0,2.96/1,5.92/2}{
\begin{scope}[shift={(\off,0)}]
\draw[hair] (0,0) circle[radius=1];
\foreach \i in {0,...,15}{
\pgfmathtruncatemacro{\v}{mod(\i,2)}
\coordinate (a) at ({90+22.5*\i}:1);
\ifnum\k=2
  \ifnum\v=0 \fill[ink] (a) circle[radius=2.4pt];
  \else \filldraw[white,draw=sea,line width=1pt] (a) circle[radius=2.4pt];\fi
\else
  \ifnum\v=\k
  \ifnum\k=0 \fill[ink] (a) circle[radius=2.4pt];
  \else \filldraw[white,draw=sea,line width=1pt] (a) circle[radius=2.4pt];\fi
  \else \fill[hair] (a) circle[radius=.9pt];\fi
\fi}
\end{scope}}
\node[ink] at (0,-1.34) {$\phi+H$};
\node[ink] at (2.96,-1.34) {$\phi+\pi/m+H$};
\node[ink] at (5.92,-1.34) {Full $2m$-grid};
\end{tikzpicture}
\smallcapline{Figure 3.}{Directions only, illustrated with $m=8$. Doubling sends the union onto
$2\phi+H$. The marked directions specify no radii. The centers still have to be identified.}
\end{minipage}
\end{center}

\paragraph{Coincidence of centers.}
Take four consecutive points \emph{in the cyclic subsequence of the second group} which are equally
spaced in direction from both centers. Indeed the two cyclic orders agree by interiority. Each
deletion or insertion spoils only boundedly many adjacencies in each order, so $o(n)$ bad gaps cannot
meet every run of three gaps. The two angular steps need not coincide. With the first center at zero
write $z_j=b+Rw_j$, $w_{j+1}=e^{\ii a}w_j$, $|w_j|=1$. At either middle index the ratio
\[
 \frac{z_{j-1}z_{j+1}}{z_j^2}=1-2(1-\cos a)\frac{v}{(1+v)^2},\qquad v=b/(Rw_j)
\]
is real because the arguments of the three $z$'s are in arithmetic progression. No equality of the
two angular steps was used. Multiplying numerator and denominator by $(1+\bar v)^2$ gives
\[
     \Im\frac{v}{(1+v)^2}=\frac{(1-|v|^2)\Im v}{|1+v|^4}.
\] Since $|b|<R$, reality gives $\Im(b/w_j)=0$ at both indices. A nonzero vector $b$ cannot be parallel to both $w_1$ and $w_2$. Thus $b=0$.

Assign the actual radii to the two cosets of the first grid. Only $o(n)$ positions are missing, so a
retained outer--inner--outer triple exists. If $r\le\cos\theta$ its middle point belongs to the
closed triangle of the origin and the outer neighbors, contradicting extremality. This proves
Proposition~\ref{grid}.

\clearpage
\section{Exact counts and the cost of edits}\label{sec:edits}
Put $h=|G\setminus V|$, $a=|V\setminus G|$, $N=|G|$, so $n=N-h+a$, $h+a=o(n)$. We prove
\begin{equation}\label{edit}
 \Delta(V)\ge(1/2-o(1))n(h+a).
\end{equation}
\begin{lem}\label{cos}
On two translates of the angular mesh $2\pi/N$, each restricted to one revolution, the equation
$\cos v=A+B\cos u$ has $O(N^{2/3})$ pairs for $B>0$, $(A,B)\ne(0,1)$, uniformly.
\end{lem}
\begin{proof}
Split at sine zeros, counting endpoints separately. On each monotone branch the second derivative is
\[
 v''=\frac{B}{\sin^3v}\big[-AB+(1-A^2-B^2)\cos u-AB\cos^2u\big].
\]
The polynomial is nonzero, so boundedly many strictly convex or concave pieces suffice. Translate and
scale to the integer lattice. Consecutive chord vectors are distinct by strict slope monotonicity.
Their total coordinate variation is $O(N)$, so there are $O(L^2+N/L)$ vectors by splitting at length
$L=N^{1/3}$.
\end{proof}
\paragraph{Full rows.}
A single ring gives $\lfloor N/2\rfloor$ in every row, with equality in the sum precisely for odd
$N$. For two rings put $m=N/2$, $C=\cos\theta$. At pin radius $s$ the squared distances to step $j$
in either direction are
\[
 d_j^2=s^2+r_j^2-2sr_j\cos(j\theta),\qquad 0\le j\le m,
\]
with $r_j$ the target radius. For large $N$ the first $m$ terms increase strictly. In an
inner-to-outer transition,
$r\cos(j\theta)-\cos((j+1)\theta)$ is $r-C>0$ at zero and at least $\sin^2\theta-(1-C)>0$ otherwise.
For an outer-to-inner transition we need
$2s(\cos(j\theta)-r\cos((j+1)\theta))>1-r^2$.
At zero $1-rC>1-r^2$. For $1\le j\le m-2$ the bracket equals
\[
 (C-r)\cos((j+1)\theta)+\sin((j+1)\theta)\sin\theta .
\]
For nonpositive cosine this is at least $\sin^2\theta>1-r^2$. Otherwise it is at least
$2C\sin^2\theta-(1-C)>\sin^2\theta$ for large $N$, since $(2C-1)(1+C)>1$. Also $2s>1$.

There remains the comparison of $d_m$ with $d_{m-1}$. If the last target is outer, the squared
difference is $1-r^2+2s(1-rC)>0$. Only the half of the rows ending on the inner ring can lose one
distance. Since $d_m>d_{m-2}$ by equal target radii, equality in the sum requires and suffices for
$d_m=d_{m-1}$ in every such row, equivalently
\[
 (s+r)^2=s^2+1+2sC.
\]
Indeed, each row starts with $m$ candidate lengths, and the required average is $m-1/2$. We must lose
one in exactly $N/2$ rows. The last step has even parity when $m$ is even, so it ends on the pin's
own ring. When $m$ is odd it ends on the other ring. Thus the equations are
\[
 \begin{array}{lll}
 m\ \text{even}: & s=r, &3r^2-2Cr-1=0,\\
 m\ \text{odd}: & s=1, & (1+r)^2=2+2C .
 \end{array}
\]
Both left sides after subtraction are negative at $C$, positive at $1$, and strictly increasing
between them. The respective unique roots in $(C,1)$ are those of Theorem~\ref{main}. Each point
uniquely maximizes its radial projection since $r>C$, proving strict convexity.

\paragraph{Deletions.}
Let $K=G\cap V$, $k=N-h=n-a$, $X=V\setminus G$. Since each discarded row contributes at most $N/2$,
$\sum_{p\in K}D_p(G)\ge k(N-1)/2-O(h)$. A step disappears only if all its targets disappear. An
antipodal hole costs at most one pin. Two holes with indices $i,j$ at a symmetric step about pin
index $u$ give $2u\equiv i+j\pmod N$, hence at most two pins. The total number of missing steps at
surviving pins is at most $h+2\binom h2$. This upper bound still works for coincident step lengths.
Thus
\[
 \sum_{p\in K}D_p(K)\ge k(N-1)/2-O(h+h^2).
\]
\paragraph{Insertions as targets.}
For $x\in X$ of polar coordinates $(b,\phi)$ we have $b>0$ by interiority. A grid pin of radius $s$
and angle $u_p$ sees $x$ at the distance of a grid target of radius $R$ and angle $u_z$ only if
\[
 \cos(u_z-u_p)=\frac{R^2-b^2}{2sR}+\frac bR\cos(\phi-u_p).
\]
If $b\ne R$, Lemma~\ref{cos} gives $O(N^{2/3})$ pins because an angular pair recovers the indices
modulo a revolution. If $b=R$, then $\phi=u_z$ or $2u_p-u_z$ modulo $2\pi$, both grid positions of
radius $R$ by parity, impossible. Collisions among new targets cost at most $2\binom a2$ by
noncollinearity. Thus
\[
 \sum_{p\in K}D_p(V)\ge k(N-1)/2+ka-O(h+h^2+aN^{2/3}+a^2).
\]
\paragraph{Insertions as pins.}
The common center is interior to the hull of $V$, so the new pin $x$ differs from it.
Each circle about $x$ meets any one grid ring in at most two points. For a single ring
this gives $D_x(K)\ge k/2$ directly. For two rings, the two counts before merging sum
to at least $k/2$. An overlap between distinct radii $R,R'$ requires
\[
 \cos(u_{z'}-\phi)=\frac{(R')^2-R^2}{2bR'}+\frac R{R'}\cos(u_z-\phi).
\]
Here $R/R'\ne1$, so Lemma~\ref{cos} bounds the loss by $O(N^{2/3})$ per new pin.
Adding the two pin contributions and subtracting $\binom n2$ gives
\[
 \Delta(V)\ge k(h+a)/2-a(a-1)/2-O(h+h^2+aN^{2/3}+a^2),
\]
where the main terms follow from
\[
 \frac{k(N-1)}2+ka+\frac{ak}2-\binom{k+a}2
   =\frac{k(h+a)}2-\frac{a(a-1)}2 .
\]
For $h+a>0$ the ratio of all error terms to $n(h+a)$ is $O((1+h+a)/n+n^{-1/3})=o(1)$. This division
is valid even for a single edit. If $h=a=0$, the full-row calculation applies directly. This proves
\eqref{edit}.

\begin{proof}[Proof of Theorem~\ref{main}]
An unbounded sequence violating the bound or its equality classification would have $\Delta\le0$.
Propositions~\ref{circles} and \ref{grid} supply a subsequence with exact models. Positive edit
counts are eventually impossible by \eqref{edit}. The full-row calculation excludes every remaining
violation and verifies attainability. This subsequence argument supplies no numerical $n_0$.
\end{proof}
\clearpage
\section{Many vertices with distinct distances}\label{sec:many}
The average gives a single vertex in Corollary~\ref{pinned}. The same structural
argument also controls how widely the gain over the sum bound is distributed.

\begin{cor}\label{many}
There is an absolute constant $c>0$ such that, for every sufficiently large $n$,
at least $cn$ vertices $p$ satisfy
\[
 D_p\ \ge\ \left\lceil\frac{n-1}{2}+c\,\frac{\Delta(V)}{n}\right\rceil .
\]
\end{cor}
\begin{proof}
Write $b=(n-1)/2$ and $\Delta=\Delta(V)$. Suppose the assertion fails. For
each $j\ge2$ take an example with $n\ge j$ and fewer than $n/j$ vertices
meeting the bound for $c=1/j$. The exceptional high rows contribute at most
$nb/j$ to $\sum_p(D_p-b)$, and all other rows contribute at most $\Delta/j$.
Thus
\[
 0\le\Delta\le nb/j+\Delta/j=o(n^2)
\]
for large $j$, by Theorem~\ref{main} and $\Delta\le nb$. Pass to a subsequence
as in Proposition~\ref{grid}, and retain the notation of Section~\ref{sec:edits}.
Put $t=h+a=o(n)$.

\paragraph{Which rows survive?}
At least $N/2$ grid pins have $D_p(G)=\lfloor N/2\rfloor$ by the full-row
calculation. For $t=0$ these rows suffice: in odd order $\Delta=0$, and in
even order $\Delta\le n/2$ and they have $D_p=b+1/2$. We may therefore take $t>0$.

For each surviving pin of this kind let $e_p$ count lengths lost on deletion
and $f_p$ count inserted targets that fail to add a length when inserted in
a fixed order. The deletion and insertion counts in Section~\ref{sec:edits} give
\[
 \sum_p(e_p+f_p)\le h^2+O(aN^{2/3})+a(a-1)=o(nt).
\]
Here the last term counts collisions between inserted targets, with at most
two pins per pair. The estimate holds even if $t$ is bounded. Consequently
all but $o(n)$ of these pins lose at most $t/4$ in this count. For them
\[
 D_p\ge\lfloor N/2\rfloor+a-t/4
 \ge (N-1)/2+a-t/4=b+t/4.
\]

\paragraph{How large can the mean gain be?}
Every retained pin has $D_p\le N/2+a$, and every inserted pin has $D_p\le n-1$.
Hence $\Delta\le k(t+1)/2+ab\le3nt/2$. The preceding rows, at least
$n/2-o(n)$ in number, all satisfy $D_p\ge b+\Delta/(6n)$. Integrality gives the
ceiling, contradicting the choice of examples for large $j$.
\end{proof}
\noindent
The fraction $1/6$ in the last step applies along the grid subsequence.
The argument does not specify a universal value for $c$.

\paragraph{A stronger conclusion.}
Theorem~\ref{F:many} in Appendix~\ref{sec:pairs} also bounds the number of unordered
equal-distance pairs at the same vertices. Its proof uses the grid estimates above.
The proofs of Theorem~\ref{main} and Corollary~\ref{many} do not depend on that appendix.

\appendix
\clearpage
\section{Angles and algebraic curves}\label{sec:A}
\subsection{A prescribed rotation at each point}
Identify the plane with $\C$. If no three of $n$ points are collinear, assigning one unit complex
number to each pin $p$ gives only $o(n^2)$ triples with $(y-p)/(x-p)$ equal to the assigned number,
$x\ne y$. The same holds for assignments at $x$ or $y$, uniformly over all assignments.

\paragraph{Small additive energy.}
For finite $A,B\subset\C$ write $E(A,B)$ for the number of solutions of $a-b=a'-b'$ with $a,a'\in A$,
$b,b'\in B$, and set $E(A)=E(A,A)$. Regrouping by $a-a'=b-b'$ and applying Cauchy--Schwarz gives
$E(A,B)^2\le E(A)E(B)$. Reflections and nonzero complex dilations preserve $E(A)$.

We first show $E(V)=o(n^3)$. Otherwise the energy form of Balog--Szemer\'edi--Gowers \cite{rs} gives
$|U|\gg n$ in $V$ with $|U-U|\ll |U|$, with constants for a fixed positive lower bound on $E(V)/n^3$.
Pl\"unnecke--Ruzsa gives $q=|2U-2U|\ll |U|$. Torsion-free modeling \cite[Lemma 11.2]{sand} embeds at
least half of $U$ by a Freiman $2$-isomorphism into $\Z/q\Z$. Integer representatives have positive
density, hence contain a nontrivial three-term progression \cite[Theorem 1.2]{km}. Pulling back
contradicts noncollinearity.

\paragraph{Encoding the assignment.} Ignore angle factor $1$. For assignments at $p$ and $x$
respectively use the complex affine maps
\[
 g_p(z)=\lambda_p z+(1-\lambda_p)p,\qquad
 g_x(z)=(1-\lambda_x)z+\lambda_x x.
\]
Each family separately has distinct fixed points. Interchanging targets inverts the factor. Fix
$\alpha>0$, let $r(g)=|V\cap g(V)|$ and retain $S=\{g:r(g)\ge\alpha n\}$ of size $s$. In parameter
space $(a,b)$ for $az+b$, let $m$ be the maximum occupancy at fixed slope and $M_*$ the maximum on
any complex line. At the maximizing slope,
$m\alpha^2n^2\le E(V,aV)\le E(V)$ by Cauchy--Schwarz on difference frequencies. A nonvertical line
specifies $g(u)=v$. For $u=v$ there is at most one map. Otherwise the first family has fixed points
on a bisector. In the second family $g(z)=v+(1-\lambda_x)(z-u)$, so for each $z\ne u$ distinct maps
give distinct images on the circle of center $v+z-u$ and radius $|z-u|$. Different inputs give
different circles. Their incidences with $V$ total $O(n^{3/2})$ by counting pairs of circles through
each point and applying Cauchy--Schwarz. Each map gives at least $\alpha n-1$ incidences. Hence
$m,M_*=o(n)$.

\paragraph{Rich quotients.} Let $w(h)$ count representations $h=(g')^{-1}g$ from $S^2$. For $z\in V$
let $d_z$ count maps of $S$ hitting $z$ from $V$. Each ordered pair of hits provides a match for the
corresponding quotient, so
\[
 \sum_h w(h)r(h)\ge\sum_z d_z^2\ge (\alpha ns)^2/n.
\] At least half comes from $r(h)\ge\alpha^2 n/2$. The complex incidence theorem \cite{toth} on $V\times V$ gives $O(n^4/t^3+n^2/t)$ maps with $r\ge t$ for large $t$, hence $\sum r^2\ll n^3/\alpha^2$ on the retained part by dyadic summation. By Cauchy--Schwarz and \cite[Theorem 2.1]{aff},
\[
 \alpha^6s^4/n\ll\sum w^2\ll m^{1/2}s^{5/2}+M_*s^2 .
\]
Thus $s=o(n)$ for each fixed $\alpha$. The omitted contribution is at most $\alpha n^2$. Let $\alpha$
decrease to zero.

\subsection{Exclusion of additive parametrizations}
\begin{lem}\label{rigid}
For nonconstant real analytic planar arcs $p,x,y$, suppose $p$ and at least one target arc contain no
open segment of a line or circle. On no open rectangle can one have
\begin{equation}\label{translate}
 |x(u)-p(t)|^2=|y(u+t)-p(t)|^2.
\end{equation}
\end{lem}
\begin{proof}
We first reduce the identity to one involving finitely many frequencies.
Shift origins to an interior point. Put $A=(|x|^2,x_1,x_2)$, $B=(|y|^2,y_1,y_2)$,
$c(t)=(1,-2p_1,-2p_2)$ and $D=d/du$. In analytic germs at zero, formally in $t$, $c(t)A=c(t)e^{tD}B$.
Localize the $\C[D]$-module generated by the six entries to $\C(z)$, with $D$ acting by $z$. In each
basis coordinate clear the six denominators once. Then
\[
 \sum_i c_i(t)a_i(z)=e^{tz}\sum_i c_i(t)b_i(z),\qquad a_i,b_i\in\C[z].
\]
This holds coefficientwise and hence for every $z$ throughout the common convergence interval of the
$c_i$. At fixed small nonzero $t$ both polynomials vanish, since $e^{tz}$ is not rational in $z$. The
$c(t)$ span dimension three by noncollinearity of the arc. All localized generators vanish, so each
is killed by a nonzero constant-coefficient differential operator. Each component therefore solves a
linear ordinary differential equation with constant coefficients. Thus the complex coordinates of
$x,y$ are exponential polynomials.

Write a complex coordinate as a finite sum of $P_\lambda(u)e^{\lambda u}$. For fixed $t$ the
coefficients of each power of $u$ at each exponent in \eqref{translate} agree, by linear independence
of exponential monomials. If the largest real part is $a>0$, take the largest degree $j$ at that real
part. In the squared norms only products of two such top terms can contribute at degree $2j$ and
exponent $2a$. To have zero imaginary frequency the two terms must have identical exponents. Thus,
for the respective leading coefficients $c_\lambda,d_\lambda$ (using zeros for missing terms),
\[
 \sum_{\Re\lambda=a}|c_\lambda|^2
   =e^{2at}\sum_{\Re\lambda=a}|d_\lambda|^2 .
\]
At least one side is positive, a contradiction as $t$ varies. Replacing $(u,t)$ by $(-u,-t)$ excludes
negative real parts.

\paragraph{Removing the polynomial factors.} For purely imaginary exponents and largest degree $j>0$,
the leading sums satisfy $|H_x(u)|^2=|H_y(u+t)|^2=R^2>0$. Indeed, the leading equality holds for
independently varying $u$ and $u+t$. If a leading sum had two extreme frequencies, the coefficient at
their positive difference in its squared modulus would be the product of two nonzero coefficients,
one conjugated. Thus each has a single frequency. For $j\ge2$, at degree $2j-1$ the zero frequency
has an unmatched $2jR^2t$, since the pin terms have degree at most $j$. For $j=1$ write $x=uH_x+J_x$
and similarly for $y$. Then
\[
 \Re\big(\overline{H_x(u)}(J_x(u)-p(t))\big)
 =R^2t+\Re\big(\overline{H_y(u+t)}(J_y(u+t)-p(t))\big).
\]
Here $J_x,J_y$ are trigonometric polynomials. If both leading frequencies are nonzero the constant
frequency again contradicts this. If just one is nonzero, comparison at its absolute frequency makes
a nonconstant affine function of $p$ or $\bar p$ have constant modulus. Indeed only one side has a
pin term at that frequency, and translation on the other side merely multiplies its fixed coefficient
by a unit complex number. This confines the pin to a circle or a point. If both are zero, every
nonconstant frequency of each projection onto its leading vector vanishes by the varying phase. The
perpendicular real trigonometric parts cannot have positive maximum frequency $b$ either. At degree
zero and frequency $2b$ their squares give constants differing by a factor $e^{2\ii bt}$, at least
one nonzero. This would leave two lines.

\paragraph{The extreme frequencies.}
Only finite trigonometric sums remain. At frequency zero the difference of the squared distances is
affine in the pin. Its linear part is $-2$ times the difference of the constant vectors. Since the
pin arc lies on no line, these vectors agree. Translate the common vector away. Let $M$ be the
largest absolute frequency. Neither spectral width can exceed $M$, by comparison of the largest width
in the squared norms. A side attaining $M$ thus has frequencies of one sign and width strictly less
than $M$. At frequency $M$ this side now has only a pin term. If the other side misses $M$ in
absolute value, its only possible term is a constant times $e^{\ii Mt}$, forcing $|p|$ constant. If
the two sides attain $M$ with the same sign, their pin terms are proportional to the same $p$ or
$\bar p$, forcing $e^{\ii Mt}$ constant on an open interval. Conjugating if necessary, write
$x=\sum_{s>0}a_s e^{\ii su}$, $y=\sum_{s>0}b_s e^{-\ii su}$. For positive-frequency coefficients
$A_s,B_s$ of the squared norms,
\[
 A_s-a_s\bar p=e^{\ii st}(B_s-\bar b_s p).
\]
\paragraph{The rotating lines.}
The difference of squared moduli has form $\alpha|p|^2+2\Re(\beta p)+\gamma$. Its zero set contains
the pin arc. A nonzero polynomial of this form could vanish only on a circle, a point or a line, or
nowhere. Hence the polynomial vanishes identically. Thus $|a_s|=|b_s|$. If zero then $A_s=B_s=0$ by
phase variation. Otherwise the two affine expressions have a common zero $q_s$ and $p(t)$ lies on a
line through $q_s$ of direction $\phi_s-st/2$ modulo $\pi$. Explicitly, evaluation at the zero of the
left side gives
\[
 q_s=\overline{A_s/a_s}=B_s/\bar b_s,\qquad
 a_s\overline{(p-q_s)}=e^{\ii st}\bar b_s(p-q_s).
\]
Taking arguments yields the asserted line, with $\phi_s$ independent of $t$. We have $q_M=0$, and
$q_r\ne0$ for every smaller frequency present, since two origin lines of different speeds would force
$p=0$.

A single frequency gives two circles. Otherwise let $b<M$ be the minimum. Then
$A_{M-b}=a_M\bar a_b\ne0$, so $M-b$ occurs. Substitution of $p=R(t)e^{\ii(\phi_M-Mt/2)}$ with signed
real $R(t)$ gives
\[
 R(t)\sin(\alpha_r-(M-r)t/2)=|q_r|\sin(\beta_r+rt/2).
\]
Here $\alpha_r=\phi_M-\phi_r$ and $\beta_r=\arg q_r-\phi_r$. If $b\ne M-b$, eliminate $R$ between $b$
and $M-b$. On one side are two sines with absolute frequency $b/2$ and on the other two with absolute
frequency $(M-b)/2$. Each product has a nonzero coefficient at twice its individual frequency because
both amplitudes are nonzero. Thus $M=2b$. No intermediate frequency can occur since $A_r=0$ above the
width $b$, forcing $q_r=0$. Shift the input origins for $x$ and $y$ independently, adjusting $t$ by
the difference of the shifts. This preserves \eqref{translate} on a translated rectangle. Since the
moduli agree, we may thus arrange $a_b=b_b>0$. Now $A_b=a_{2b}\bar a_b$ and $B_b=b_b\bar b_{2b}$. The
common zero at $b$ gives $a_{2b}=b_{2b}=B\ne0$. With $w=e^{\ii bt}$,
$B\bar p=w^2\bar Bp$ and $B-\bar p=w(\bar B-p)$. Substitute $\bar p=B-w\bar B+wp$ in the first
identity. Rearrangement gives
\[
           (B-w\bar B)(B+wp)=0 .
\]
The first factor cannot vanish on an interval, so $p=-B/w$ on an open subinterval. This confines $p$
to a circle, the last contradiction.
\end{proof}

\clearpage\subsection{Triples on three curves}\label{threecurves}
We need a bound when all three entries of a triple are constrained to curves. For three sets of size
at most $n$ on real algebraic curves of degree at most $d$, count triples $(p,x,y)$ with
$|p-x|=|p-y|$ and $x\ne y$. If the pin curve and one target curve have no line or circle component,
the count is $O_d(n^{11/6})$. The third curve may contain lines or circles.

\paragraph{Passing to a surface.}
Decompose the curves into irreducible components and then into injective analytic semialgebraic
charts, leaving boundedly many exceptional points. We use uniform semialgebraic decomposition and
elimination, with coefficients treated as parameters \cite{coste}. A pin at the center of a circular
third component costs $O_d(n)$ and is removed. In every remaining two-coordinate fiber the last point
lies on a circle about the pin or on the bisector of distinct targets. B\'ezout bounds all these
fibers. Fixing even one exceptional chart point consequently costs $O_d(n)$.

In three chart parameters the relation has empty interior by these fiber bounds. A formula without
quantifiers for it uses boundedly many polynomials of bounded degree. At every solution some nonzero
test polynomial must vanish, since otherwise all signs persist in a neighborhood. Split their zero
sets into irreducible factors. Strata of dimension at most one contribute $O_d(n)$ by subdividing
into arcs injective in one coordinate and isolated points.

\paragraph{The additive alternative.}
On any factor supporting a two-dimensional piece, choose a relatively open smooth patch in the
relation, away from the other factors. A real irreducible factor with such a patch is absolutely
irreducible, since distinct conjugate factors would intersect in dimension at most one. All three
variables occur by the finite fibers. Apply Raz, Sharir and de Zeeuw \cite[Theorems 1.1 and 1.3]{rsz}
to this factor. Unless its grid count is $O_d(n^{11/6})$, on a smaller patch its equation is a sum of
three separately invertible real analytic functions, one in each parameter, equal to zero. We can
choose this patch inside the relation because the exceptional locus has dimension at most one. Using
these functions as local parameters and changing signs expresses the last parameter as $u+t$. This is
exactly \eqref{translate}, excluded by Lemma~\ref{rigid}.

\subsection{Compositions with one free planar label}\label{charts}
Let $a(s),b(t)$ be injective analytic semialgebraic charts as in
Appendix~\ref{threecurves} on irreducible curves of degree at most $d$, neither a line
nor a circle. We require the chart graphs, the indexed branch families below and all their
domains to have semialgebraic complexity bounded in terms of $d$ alone. The number of
charts and indices is subject to the same restriction. These choices precede the selection
of any finite samples.

\paragraph{Choosing the parameters.}
Apply cylindrical decomposition with the curve coefficients first, using the projection
and cell decomposition results in \cite[Theorems 1.1 and 1.3 and the discussion of
cylindrical decomposition]{coste}. On each one-dimensional piece use one coordinate as
parameter, splitting at singularities and critical points of the projection. For example,
away from zeros of $P_y$ on $P(x,y)=0$, the implicit function theorem gives analytic
graphs over $x$. The common zeros of $P,P_y$ are bounded in number by B\'ezout, since
the irreducible curve is not a vertical line. This gives finitely many graph descriptions
for the whole family at a fixed degree. Specializing the coefficients preserves the
complexity bound. An arbitrary analytic change of parameter need not preserve it.

Use a free planar label $u$ in either of the following equations $G(u,s,t)=0$.
\begin{align*}
 \text{Target (T)}\qquad&G=|u-a(s)|^2-|b(t)-a(s)|^2, \qquad u\ne b(t),\\
 \text{Pin (P)}\qquad&G=|u-a(s)|^2-|u-b(t)|^2, \qquad a(s)\ne b(t).
\end{align*}
\paragraph{Indexing the branches.}
Impose the displayed target exclusions before decomposition. For fixed $u$, fixing one
parameter leaves only boundedly many values of the other. In (P) intersect the other
curve with a circle centered at $u$. In (T) use a circle about $a(s)$ when $s$ is fixed,
and the bisector of $u,b(t)$ when $t$ is fixed. If $u=b(t)$ there is no admissible record.

Decompose with the coefficients and $u$ first, then $s$, then $t$. Finite fibers leave
isolated records and graphs $t=f_u(s)$ on open intervals. Refine into analytic cells.
No branch is constant by the reverse fiber bound. The zeros of its derivative are discrete
and semialgebraic, hence finite, uniformly by decomposition with the same parameters.
Cutting there gives analytic diffeomorphisms onto their images. Index each resulting family
by its cell. Each index has at most one input interval at a fixed label, and the domains
and graphs have the required uniform descriptions. Endpoints and isolated records cost
$O_d(1)$ per label.

\paragraph{Exceptional chart points.}
For sets of size at most $n$, the boundedly many omitted chart points cost $O_d(n)$
records in all. In (P), fix the exceptional target and each pin in turn, and intersect
the other target curve with the resulting circle. In (T), an exceptional pin is handled
by fixing each free target and intersecting the constrained target curve with a circle.
For an exceptional constrained target, each distinct free target gives a bisector meeting
the pin curve in $O_d(1)$ points.

\paragraph{Constant bisectors.}
In (P) discard branches along which the bisector is constant. Each such line reflects one curve onto
the other, since an open arc is reflected and irreducibility extends the identity. Infinitely many
axes would, on composing with one fixed reflection, give infinitely many orientation-preserving
symmetries of the first curve. This is a semialgebraic group, so it would contain a nonconstant
smooth arc, with nonzero derivative at the identity after translation and restriction. Its
infinitesimal field is a nonzero translation or rotation tangent to the smooth curve. Away from a
possible fixed point, its integral curves are lines or circles, a contradiction. Thus there are
boundedly many axes by uniform finiteness. Each contains at most two pins of $V$, costing $O_d(n)$
records in all.

\begin{lem}[Multiplicity of a composition]\label{carrier}
Use the uniform charts and indexed branches of Appendix~\ref{charts}, with constant
bisectors removed in (P). Fix either role and one branch index. For distinct $u,u'$ with common open input interval, the graph
\[
   \big\{(f_u(s),f_{u'}(s)):s\text{ in the common interval}\big\}
\]
lies on a unique irreducible algebraic curve $H$ of bounded degree. For fixed $H$, its producing
pairs have bounded fibers under both projections, and the first labels lie on an algebraic curve of
bounded degree. The bounds depend only on $d$.
\end{lem}
\begin{proof}
Elimination places the graph on a finite union of curves of bounded degree, as in
Appendix~\ref{threecurves}. The parameter interval is connected. A finite product of analytic
functions that vanishes identically has an identically vanishing factor. An infinite arc cannot lie
on distinct irreducible curves, giving uniqueness.

\paragraph{One branch on a rectangle.}
For fixed $H$, let $\mathcal P_H$ consist of the pairs $u\ne u'$ producing $H$ on an open interval.
This is a semialgebraic condition of bounded complexity, including the quantifier over intervals.
Outside finitely many singularities and critical values of the two projections, $H$ has finitely many
local graphs $t'=h(t)$ with $h$ analytically invertible. Neither projection is constant. For each
producing pair the exceptional graph points exclude just finitely many inputs.

Suppose the pairs vary over a smooth semialgebraic patch of dimension $j$. The set of pairs together
with allowed inputs has dimension $j+1$ because the input fibers contain intervals. Subdividing it
and shrinking an open part gives a product of a smaller patch and an input interval on which
\begin{equation}\label{fixedbranch}
 f_{u'}(s)=h(f_u(s))
\end{equation}
with a single $h$ and with the selected functions analytic in all parameters. To see why shrinking
suffices, take a full-dimensional cell of analyticity, choose an interior point whose output is
regular on $H$, and restrict the outputs to one graph neighborhood there.

\paragraph{Fibers.}
If one first label admitted infinitely many mates, its fiber would contain an arc. Apply
\eqref{fixedbranch} there. All those mates have the same outputs for the whole input interval. In (T)
two distinct mates would then put $a(s)$ on their bisector for all $s$. In (P) each mate must lie on
the same two distinct bisectors chosen along the output branch, which determines it uniquely.
Reversing the roles via $h^{-1}$ gives the other fiber bound. Uniform finiteness makes both bounds
independent of the coefficients of $H$.

\paragraph{What a two-dimensional family would imply.}
Since the projections have finite fibers, the dimension is at most two. If it is two, take a smooth
two-dimensional piece. Each projection has rank two on a dense open part, since lower constant rank
on an open part would give positive-dimensional fibers. Thus locally $u'=F(u)$ for a real analytic
diffeomorphism $F$ on a planar open set. Use the preceding rectangle argument with $j=2$.

We need to vary the label along a fixed level curve without changing the analytic branch. Put
$t=f_u(s)$. Differentiation gives
\[
 \nabla_uG+G_t\nabla_u f_u(s)=0,\qquad
 \nabla_uG=\begin{cases}2(u-a(s))&\text{in (T)},\\
                         2(b(t)-a(s))&\text{in (P)}.\end{cases}
\]
Both gradients on the right are nonzero, since coincidence of the targets has been excluded. Hence
$G_t\ne0$ and $\nabla_u f_u(s)\ne0$. The implicit function theorem gives a unique nearby solution in
$t$. For fixed $s,t$, every nearby label on $G(u,s,t)=0$ therefore stays on the chosen branch. Also
$(u,s)\mapsto(s,f_u(s))$ has rank two, so the pairs $(s,t)$ contain an open rectangle. By
\eqref{fixedbranch}, $F$ takes the indicated level arcs to the level arcs specified by $s,h(t)$.

\paragraph{The circle family (T).}
These level arcs are concentric in source and image, with center $a=a(s)$. Differentiating along a
tangent gives
\[
 \det\big(DF(u)^{\mathsf T}(F(u)-a),u-a\big)=0.
\]
For fixed $u$ outside the first curve the polynomial in $a$ has degree at most two, vanishes on the
chart, and also vanishes at $a=u$. If nonzero it must be a scalar multiple of the irreducible curve
equation, which has degree at least two. The extra zero precludes this. The quadratic part now says
$DF(u)^{\mathsf T}v$ is parallel to $v$ for all $v$, so the derivative is a nonzero scalar matrix.
The linear part then gives $F(u)=u$, contrary to $u\ne u'$.

\paragraph{The line family (P).}
The level arcs are segments of perpendicular bisectors. At fixed $u$ they have infinitely many
directions, since a constant bisector was discarded and all pass through $u$. The homogeneous cubic
in $v$
\[
             \det(DF(u)v,D^2F(u)[v,v])
\]
vanishes in all these directions, hence identically. Write $F_i=\partial_i F$ and use the
basis $F_1,F_2$. The two coordinate directions give $F_{ii}=2\alpha_i F_i$. Set
$F_{12}=aF_1+bF_2$. For $v=(s,t)$ the determinant in this basis reduces to
\[
             2st\big((b-\alpha_1)s+(\alpha_2-a)t\big)=0 .
\]
Hence $a=\alpha_2$, $b=\alpha_1$, or equivalently
\[
             F_{ij}=\alpha_i F_j+\alpha_j F_i .
\]
In $\partial_2 F_{11}=\partial_1 F_{12}$ compare the coefficients of $F_2$ and $F_1$
in turn. This gives
\[
 \partial_1\alpha_1=\alpha_1^2,\qquad
 2\partial_2\alpha_1-\partial_1\alpha_2=\alpha_1\alpha_2 .
\]
Interchanging $1,2$ and solving the two mixed equations gives
$\partial_i\alpha_j=\alpha_i\alpha_j$ for all indices. Thus the one-form with
coefficients $\alpha_i$ is closed. On a small disk take a potential $\varphi$ and set
$r=e^{-\varphi}$. Then $r_i=-r\alpha_i$ and
\[
  r_{ij}=r(\alpha_i\alpha_j-\partial_i\alpha_j)=0,\qquad
  (rF)_{ij}=r_i F_j+r_j F_i+rF_{ij}=0 .
\]
Both $r$ and $rF$ are affine. Their quotient expresses $F$ as a projective map.
The matrix is invertible, since a singular matrix would place the image in a projective
line, contrary to the rank of $DF$.

\paragraph{Dual coordinates for the bisectors.}
Set $L(z)=(z_1,z_2,-|z|^2/2)^{\mathsf T}$ and put
\[
      A=L(a(s)),\qquad B=L(b(t)),\qquad C=L(b(h(t))).
\]
The line through the labels equidistant from $a(s)$ and $b(t)$ has homogeneous coefficients $A-B$.
The inverse transpose $T$ of the projective matrix thus satisfies
\begin{equation}\label{dual}
                T(A-B)\parallel A-C
\end{equation}
on a rectangle of independent $s,t$. Neither lifted arc $A$ nor $B$ lies in an affine plane, since
such a plane projects on the paraboloid to a line, circle, point or empty set. A scalar $T$ gives the
excluded identity map. Suppose henceforth that $T$ is nonscalar.

\clearpage\paragraph{Continuation in the multiplier.}
Fix $t$ and write $T(A-B)=\lambda(A-C)$. A constant $\lambda$ on an interval would confine $A$ to a
proper affine subspace. For infinitely many values of $\lambda$ outside the spectrum of $T$,
\[
               A=(T-\lambda I)^{-1}(TB-\lambda C).
\]
Any polynomial vanishing on the $A$-arc therefore vanishes identically after this rational
substitution. Letting $\lambda$ tend to $0$ and to infinity places $B$ and $C$ in its Zariski
closure. This argument continues polynomial identities only. Neither limiting point needs to be in
the original chart.

Take two distinct generic parameters $t_1,t_2$. Substitute $A=B_2$ in the minors of \eqref{dual} for
$t_1$ and $A=B_1$ for $t_2$. The same direction $T(B_2-B_1)$ occurs in both, so
\begin{equation}\label{cross}
                  B_1-C_2\parallel B_2-C_1 .
\end{equation}
If $B=C$ throughout, then for fixed $t$ the vectors $A-B$ are eigenvectors. Continuity on an interval
fixes their eigenvalue, again impossible. Otherwise shrink to $B\ne C$.

\paragraph{Excluding concurrence.}
Equation~\eqref{cross} puts each generic pair of lines $B_i C_i$ in a common plane. They intersect
projectively. Fix two distinct such lines. Every line meeting both either belongs to their plane or
passes through their intersection. If any line leaves that plane, all lines in it must pass through
the intersection as well. Thus the family is coplanar or concurrent, and coplanarity contradicts the
nonplanarity of $B$.

At a finite common point $O$ put $C_i-O=k_i(B_i-O)$. With $v_i=B_i-O$ the two vectors in
\eqref{cross} are $v_i-k_jv_j$ and $v_j-k_iv_i$. For independent $v_i,v_j$ the determinant of their
coefficient vectors is $1-k_i k_j$, so $k_i k_j=1$. Three generic directions force all $k_i=1$ or all
$k_i=-1$. The first gives $B=C$. In the second, $B+C=2O$ makes $b(t)+b(h(t))$ and
$|b(t)|^2+|b(h(t))|^2$ constant. Hence $b(t)$ lies on a circle about the midpoint of the first sum.
At infinity write $C_i=B_i+d_i v$ for a fixed direction $v$. Writing $w=B_i-B_j$,
equation~\eqref{cross} gives $w-d_jv\parallel-w-d_iv$. If $w,v$ are independent, their coefficients
give $d_i+d_j=0$. Three choices force zero displacement. These conclusions apply on an interval. In
passing from generic pairs to the whole interval we use only the vanishing of the relevant minors,
which persists by continuity. All possibilities have now been excluded.

The first projection of $\mathcal P_H$ has dimension at most one. Eliminate the other variables and
multiply the nonzero polynomials in a sign description of the projection. This product vanishes on
it, since a point with no zero sign would be interior. Its degree is uniformly bounded, completing
the proof.
\end{proof}

\clearpage\subsection{A free target and two constrained roles}
\begin{prop}\label{free}
When the pin and one target range over sets of size at most $n$ on algebraic curves of degree at most
$d$ without line or circle components, the other target may range over any set of size at most $n$.
The triple count is $O_d(n^{2-\eta_d})$ for some $\eta_d>0$.
\end{prop}
\begin{proof}
Use the uniform decomposition (T) of Appendix~\ref{charts}. Fix a chart pair and branch index giving $\rho n^2$ records. Discard labels with
fewer than $\rho n/2$ hits. At least $\rho n^2/2$ records remain. If $d_s$ is the number at a shared
input $s$, then
\[
       \sum_s d_s(d_s-1)\ge \rho^2 n^3/4-n^2.
\]
Assume $\rho^2 n$ exceeds a sufficiently large constant, since otherwise the conclusion follows. Each
pair of distinct labels shares at most $n$ inputs. Removing pairs sharing fewer than $c\rho^2 n$ for
a small constant $c$ leaves $\gg\rho^2 n^2$ pairs. Each supplies at least $r=c\rho^2 n$ distinct
points of the output grid on a carrier.

Let $D'$ bound carrier degree and put $k=(D')^2+1$. Distinct carriers meet in fewer than $k$ points
by B\'ezout, so any $k$ distinct points determine at most one. Applying the Pach--Sharir incidence
bound \cite{ps} to the grid of at most $n^2$ points gives
\[
 \#\{H:\text{at least }r\text{ hits}\}
 \ll_d n^{2k}/r^{2k-1}+n^2/r
 \ll_d n\rho^{-(4k-2)}.
\]
In detail, write $J$ for the number of such carriers. Split each into boundedly many simple arcs,
discarding boundedly many exceptional points. The remaining arcs have bounded pairwise intersection
number and bounded multiplicity through any $k$ points. The incidence estimate reads
\[
   rJ\ll_d (n^2)^{k/(2k-1)} J^{(2k-2)/(2k-1)}+n^2+J.
\]
For $r$ sufficiently large the final term can be absorbed on the left. If the first term dominates,
dividing by $J^{(2k-2)/(2k-1)}$ and raising to the power $2k-1$ gives the first bound. Otherwise
$J\ll_d n^2/r$.

For a fixed carrier its first labels lie on a bounded-degree curve by Lemma~\ref{carrier}. The
estimate in Appendix~\ref{threecurves} bounds the total number of hits of these labels by
$O_d(n^{11/6})$. This estimate allows the new curve to have lines or circles. Each retained label
gives at least $\rho n/2$ hits and has boundedly many mates. Thus
\[
 \rho^2 n^2\ll_d n\rho^{-(4k-2)}\, n^{5/6}/\rho,
 \qquad \rho^{4k+1}\ll_d n^{-1/6}.
\]
This gives $\eta_d=1/(6(4k+1))$. Summing over the boundedly many charts and indices and adding the
isolated records preserves the bound.
\end{proof}

\clearpage
\section{Factorization and four moving centers}\label{sec:B}
Let $S$ be a connected real analytic semialgebraic cell of bounded complexity, as in Appendix~C.
Identify planar values with complex numbers. A star conjugates coefficients, so $f^*=\bar f$ on real
points. A planar polynomial means a complex polynomial in the real coordinates of the cell,
restricted to $S$. All polynomial degrees in this appendix are at most two unless otherwise
indicated.

\begin{lem}\label{factor}
Fix $f$ of maximum real differential rank two on $S$. Suppose $q\in\C$ and $g$ satisfy
\begin{align}
 (g-q)(g^*-\bar q)&=(f-q)(f^*-\bar q),\label{norm}\\
 -v(g^*-\bar q)-\bar v(g-q)&=(w-v)(f^*-\bar q)+(w^*-\bar v)(f-q)\label{der}
\end{align}
for some constant $v\ne0$ and polynomial $w$. Outside a real algebraic curve of uniformly bounded
degree in $q$, all records split into boundedly many classes. Within a class there is a common choice
$(x,u)=(f,q)$ or $(f^*,\bar q)$ and a common rational function $h$ of unit modulus on its real domain
such that
\[
 g=q+\lambda\, h\cdot(x-u),\qquad |\lambda|=1.
\]
The scalar may vary. At any nonzero distance the member's own quotient $(g-q)/(\lambda(x-u))$
evaluates the common function.
\end{lem}
\begin{proof}
We first fix $S,f$ and treat generic centers. The second part of the proof turns the resulting finite
list into a uniform assertion about all centers outside one curve.

\paragraph{The two families of divisors.}
The complex Zariski closure $W$ of $S$ is irreducible. Indeed if a product vanishes on the connected
analytic cell, one factor must vanish identically there. Since $f$ has rank two somewhere, its image
contains a real open disk. Any polynomial relation between $f$ and $f^*$ would give a relation
between two independent real coordinates on this disk, so $f,f^*$ are algebraically independent.

Pass to the affine normalization $X=W^\nu$. Work over a countable algebraically closed subfield
$k\subset\C$ containing $\ii$ and the defining data of $W,f,f^*$, the normalizations and the boundary
components used below. One can adjoin the finitely many necessary coefficients and then take the
algebraic closure. For this part assume $q,\bar q$ algebraically independent over $k$. There is no
such restriction on the coefficients of $g,w,v$.

We claim that the fibers of $f=q$ and $f^*=\bar q$ on $X_\C$ are reduced, have no common divisor, and
that \emph{every} component of the first meets \emph{every} component of the second in the affine
variety.

To prove this, set $f_1=f$, $f_2=f^*$ and let $K_i$ be the relative algebraic closure of $k(f_i)$ in
$k(X)$. It is a finite extension. In fact, choose a transcendence basis of $k(X)$ over $k(f_i)$.
Adjoining these independent variables preserves the degree of each finite algebraic subextension,
while $k(X)$ has finite degree over the resulting rational function field. These degrees are
therefore bounded.

Normalize the two affine lines in $K_i$ to obtain curves $C_i$ finite over the lines. Their affine
coordinate rings embed in $k[X]$ by integral closedness, giving morphisms $X\to C_i$. For either
morphism the generic fiber is geometrically integral. Its function field contains no further
algebraic extension of the base field $K_i$, and separability holds in characteristic zero
\cite{stacks}. Every lift of the transcendental value $q$ or $\bar q$ to the corresponding $C_i$ is
generic over $k$ and avoids the branch locus. The fiber over the original value is therefore a
disjoint union of reduced integral fibers over the lifts.

The map $X\to C_1\times C_2$ is dominant. Its composite to the affine plane is dominant by algebraic
independence, and the intervening map is finite. A pair of lifts is generic on the product, since a
proper closed subset defined over $k$ would have image of dimension at most one in the plane. The
joint fiber is thus a base change of a nonempty generic fiber of dimension $\dim X-2$. Over $\C$ it
has a point. This proves both the cross-intersections and the absence of a shared divisor.

\paragraph{A single orientation.}
At an intersection of the two fibers, \eqref{norm} forces one left factor to vanish. In \eqref{der}
the right side vanishes, and $v,\bar v$ are nonzero. The other left factor must therefore vanish as
well. At each prime component the right side has order one, so precisely one left factor takes it. If
two intersecting components went to the same factor, the other factor would vanish there and, by the
principal ideal theorem, have a divisorial zero through that point. But just one component of each
family passes through it, and both have already been assigned. Equation~\eqref{norm} allows no third
divisor there. Complete cross-intersection therefore assigns to $g-q$ the entire zero divisor of
$f-q$ or of $f^*-\bar q$. In either case choose $x-u$ to be the corresponding denominator. The
rational function $H=(g-q)/(x-u)$ and its inverse have no poles in codimension one. Normality makes
both regular on the affine variety.

\paragraph{A finite list for fixed data.}
On the normalized projective closure its divisor is supported on finitely many boundary primes. At
each prime the space of quadratics has valuations bounded below by the minimum on a basis. The
valuations of $f-q,f^*-\bar q$ are fixed except possibly at a single exceptional value each, avoided
by transcendence. Equation~\eqref{norm} therefore bounds the numerator valuation above as well. Thus
the valuation of $H$ at each boundary prime is an integer in a fixed finite interval. There are
finitely many possible divisors. Two quotients with the same divisor differ by a constant by
normality and completeness \cite{stacks}, and it has modulus one on $S$. This proves finiteness for
generic values with $S,f$ fixed.

\paragraph{Uniformity without a bound on the boundary.}
The preceding argument bounds the number of generic quotients up to scalar for fixed data. Its
boundary primes need not be described uniformly. Instead we give each oriented quotient a code
defined entirely on the original real cell.
For either orientation write $R=g-q$, $T=x-u$ and form the linear space
\[
        \mathcal L(R,T)=\{(A,B):\deg A,\deg B\le 2,\ AT=BR\text{ on }S\}.
\]
Fix one ordered list of evaluation points for $S$, independent of the record. Choose it
semialgebraically so that evaluations separate restrictions of all polynomials of degree
at most four. At each step choose a point reducing the kernel on the restriction space.
Its dimension is bounded by the monomial count.

Use the first point where some $(A,B)\in\mathcal L(R,T)$ has $B\ne0$. Such a point
exists since $(R,T)$ belongs to the space and $T$ is not identically zero. There the value
$\zeta=A/B$ is independent of the pair by cross multiplication on the dense set $T\ne0$
and continuity. By \eqref{norm}, $|\zeta|=1$. Encode the orthogonal projection in real
coefficient coordinates onto
\[
 \mathcal L(R/\zeta,T)=\{(A/\zeta,B):(A,B)\in\mathcal L(R,T)\}.
\]
\clearpage\noindent Only the first coordinate is scaled. Replacing $R/T$ by a unit multiple preserves the
available denominators and scales $\zeta$ by that unit, leaving the code unchanged.
Conversely equal codes give the same normalized quotient by cross multiplication.

\paragraph{Which codes persist?} Keep a code in a given orientation if the centers of records realizing it in that orientation contain an open disk. Each record has two candidate codes, and the generic argument ensures at least one belongs to a finite list for its orientation. We show that each kept code is itself on that list.
Otherwise, for every independent center in its disk, a record realizing this code would have to use a
code from the opposite finite list. For a fixed representative of that opposite code, the ratio of
the two representatives would be, up to a scalar,
\[
                     (f-q)/(f^*-\bar q)
\]
or its inverse. Two distinct centers cannot give proportional ratios. Cross multiplication would give
a polynomial identity in the independent $f,f^*$, whose linear coefficients force the centers equal.
Each opposite code can explain at most one center. This contradicts the existence of infinitely many
independent centers in the disk.

\paragraph{The exceptional centers.}
Now remove each record for which at least one of its two codes is kept. The projection of the
remaining records to the center plane has empty interior. Otherwise a disk would be covered by the
finitely many empty-interior semialgebraic projections of unused generic codes together with the
countably many proper real algebraic loci of dependence over $k$. All these sets are nowhere dense
after closure, contrary to the Baire category theorem.

The coding, open-disk test and residual projection have real formulas of bounded complexity. Uniform
semialgebraic finiteness thus bounds the number of kept codes. As in Lemma~\ref{carrier}, elimination
covers the residual projection by the zero set of a nonzero polynomial of uniformly bounded degree.
Assign each record outside this exceptional curve to one kept orientation that covers it, with $h$
the normalized representative.
\end{proof}

\paragraph{Obtaining the derivative.}
Here we specify the source of \eqref{der}, which is required in addition to the distance identity.
For fixed $g$ consider the coefficient set of all $(f,q)$ satisfying \eqref{norm}. Stratify into
boundedly many connected analytic cells of constant projection rank to $q$. On a rank-zero cell the
center is constant. Together these cells give at most a bounded number of centers. On a positive-rank
cell, choose a tangent vector whose projection is nonzero and an analytic arc through the given point
with that tangent. Along the arc $q'=v\ne0$ and $w=f'$ is still a polynomial of degree at most two.
Indeed, differentiating on the real cell gives
\[
  2\Re\big(-v\overline{(g-q)}\big)
    =2\Re\big((w-v)\overline{(f-q)}\big).
\]
This is \eqref{der}. We have varied a point of the coefficient set while fixing $g$. In Appendix~C a
single fixed left tuple supplies $g$, and the positions of that tuple supply distinct $q$'s. Only
boundedly many positions can land in the rank-zero cells, even if the observed records are isolated
within the finite sample.

\clearpage\subsection*{Four moving centers}
\begin{lem}\label{four}
Fix four target polynomials $g_i$ on $S$. Suppose
$g_i=q_i+\lambda_i\,h\cdot(x-u_i)$ for four distinct centers with no three collinear and
not all cocircular. Choose one orientation for the entire quadruple, either $u_i=q_i$
for every $i$ or $u_i=\bar q_i$ for every $i$. Here $x$ is a planar polynomial of degree
at most two with maximum real rank two, $h$ is a nonconstant rational function of unit
modulus on $S$ wherever defined, and the unit scalars $\lambda_i$ are not all equal.
Only boundedly many ordered center quadruples are possible, even allowing $x,h,\lambda_i$
to vary.
\end{lem}
\begin{proof}
Absorb $\lambda_1$ into $h$, writing $h=(g_1-q_1)/(x-u_1)$. This expression gives $h$ a rational
representation of bounded degree regardless of its original presentation. All requirements are
semialgebraic of bounded complexity. Infinitely many center tuples give an analytic motion with some
$q_i'\ne0$. Work at a regular time on an open part of $S$ with nonvanishing denominators and full
rank for $x$. Write $\lambda_i'/\lambda_i=\ii d_i$, $h'/h=\ii R$, $B_i=q_i'/\lambda_i$. Here $R$ is
real-valued on this patch. Differentiating gives
\[
 B_i\bar h+x'-u_i'+\ii(d_i+R)(x-u_i)=0 .
\]
Subtracting, dividing by $u_i-u_j$ and taking real parts gives
\[
 \Re\left(\frac{B_i-B_j}{u_i-u_j}\bar h+
 \frac{\ii(d_i-d_j)}{u_i-u_j}x-
 \frac{u_i'-u_j'+\ii(d_i u_i-d_j u_j)}{u_i-u_j}\right)=0.
\]
If the $d_i$ differ, choose two pairs with unequal $d$-values sharing one index. Such pairs exist
since the pairs joining different value classes form a complete multipartite graph on four vertices.
The coefficients of $x$ in these two real equations are independent. In fact a real ratio of the two
complex coefficients would require the corresponding segments joining the $u_i$ to be parallel,
contradicting noncollinearity. Solving the two equations would make $x$ real affine in $\bar h$, with
at most one-dimensional image. Thus all $d_i=d$. The remaining equations prescribe a constant real
projection of $\bar h$ for each pair. Since a nonconstant arc of the unit circle lies on no line,
these projections have zero coefficient. Hence all $B_i$ agree. Returning to the complex
equations before taking real parts gives
\[
        u_i'-u_j'=-\ii(d+R)(u_i-u_j).
\]
As $u_i\ne u_j$, this determines $d+R=s$ independently of the point of $S$ at the chosen time. Hence
$u_i'=v-\ii s u_i$ for one common $v$. All four speeds $|u_i'|=|B_i|$ are equal and nonzero. If
$s\ne0$ then
\[
                   |u_i-v/(\ii s)|=|B_1|/|s|,
\]
which makes the centers cocircular in either orientation. If $s=0$, all the $q_i'$ agree and are
nonzero. Since $B_i=q_i'/\lambda_i$ is common, all the $\lambda_i$ must agree, again a contradiction.
Thus no such motion exists. Uniform semialgebraic finiteness bounds the number of possible center
tuples.
\end{proof}
\clearpage
\section{Real order, four rows and long blocks}\label{sec:C}
\subsection{A four-row estimate}
Use a list of at most $n$ targets. In each row record directed pairs $(x,y)$ with $x\ne y$,
$|p-x|=|p-y|$, forming a partial injection. Put
\begin{align*}
 m_{pq}(x,z)&=\#\{y:(x,y)\text{ recorded at }p,\ (z,y)\text{ recorded at }q\},
 \\ I(p,q,r,s)&=\sum_{x,z}m_{pq}(x,z)m_{rs}(x,z).
\end{align*}
In Section~2 the directed pair runs from the branch output to the input. Suppose $t$ rows have at
least $dn$ records each, $0<d,\tau\le1$, and each distance class on the target list has size at most
$\tau n/2$. There are
\[
 h\gg t(d\tau)^2/\log^2(2/(d\tau))
\]
rows in which at least $dn/2$ records per row can be kept with index difference at most $\tau n$ in a
single target order.

To see this, perturb pins infinitesimally in a generic direction solely to break ties in the row
permutations. Use inversion distance and choose a maximal family of $b$ permutations pairwise farther
apart than $\eta n^2$, $\eta=d\tau/16$. For $b\ge2$ sample $k=\lceil2\log(2b)/\eta\rceil$ unordered
pairs independently with replacement. The probability of missing a fixed distinction is at most
$e^{-2\eta k}$. Some sample distinguishes all permutations. The $k$ bisectors form at most
$1+k(k+1)/2$ open regions, so $b\ll\eta^{-2}\log^2(2b)$ and hence $b\ll\eta^{-2}\log^2(2/\eta)$ by
monotonicity of $u/\log(2u)$ for large $u$. Assign each row to a representative within $\eta n^2$.
The sum of absolute rank changes per row is at most $2\eta n^2$ by adjacent swaps. In the original
row permutation the endpoints were in a single tied class and therefore had rank difference at most
$\tau n/2$. A record now spanning more than $\tau n$ consumed over $\tau n/2$ in changes, and each
target occurs at most twice. Discard at most $8\eta n/\tau=dn/2$ records. Take the largest group.

If $h\ge4/d$, let $a_y$ be the retained indegrees summed over this group. If $A=\sum_y a_y$, then
$A\ge hdn/2\ge 2n$. The indegree in any one row is at most one. Consequently the ordered pairs at $y$
automatically come from different rows, and $\sum_y a_y(a_y-1)\ge A^2/n-A\ge A^2/(2n)$. Thus
\[
 \sum_{p\ne q,x,z}m_{pq}(x,z)=\sum_y a_y(a_y-1)\ge d^2 h^2 n/8
\]
on the reduced table. At most $5\tau n^2$ cells $(x,z)$ lie in the resulting band of width $2\tau n$.
Indeed both ends of a path are within $\tau n$ of the same $y$. Put
$M_{xz}=\sum_{p\ne q}m_{pq}(x,z)$. Then $(\sum M_{xz})^2\le5\tau n^2\sum M_{xz}^2$. Expanding the
last square and restoring discarded records gives
\[
 \sum_{p\ne q,\ r\ne s} I(p,q,r,s)\ge d^4h^4/(320\tau).
\]
No distinctness across the two paths is needed. The estimate uses the perturbed rows only to choose a
common order. Every retained equality concerns the original pins.

\clearpage\subsection{Blocks of fixed length}
Assume $V$ has no three collinear and $W\subset V$ satisfies
\begin{equation}\label{sparse}
 \sup_{0\ne F\in\R[X,Y],\,\deg F\le D}|W\cap\{F=0\}|=o(n).
\end{equation}
\begin{prop}\label{block}
There are absolute integers $m,D$ for which the following holds. Take two families of ordered tuples
$A=(p_1,\ldots,p_m)$ and $B=(z_1,\ldots,z_m)$ in $W$, distinct within each tuple and injective across
tuples at every fixed position in the respective family. Only $o(n^2)$ pairs $(A,B)$ admit a common
$x\in V$ with
\begin{equation}\label{true}
 |p_i-z_i|=|p_i-x|,\qquad z_i\ne x,\qquad 1\le i\le m.
\end{equation}
\end{prop}
\paragraph{Reflections with sparse inputs.}
Assign a reflection through each pin. For fixed $\alpha>0$ only $o(n)$ rows can send $\alpha n$
distinct inputs in $W$ into $V$. Each axis occurs at most twice. For the distinct rich maps
$g(z)=a\bar z+b$, say $s$ in number, maximum fixed-slope occupancy $m_0$ satisfies
$m_0\alpha^2 n^2\le E(V,a\bar V)\le E(V)=o(n^3)$. A nonvertical parameter line specifies $g(u)=v$.
For $u\ne v$ the axis is unique. For $u=v$ each output other than $u$ has distinct preimages on one
circle about $u$, at most $o(n)$ by \eqref{sparse}. Summing over outputs, and allowing one hit at $u$
per map, bounds the number of rich maps on that line by $o(n^2)/(\alpha n-1)=o(n)$. Thus maximum line
occupancy $M_0=o(n)$. Apply the common-image argument of Appendix~A to affine maps from $\bar W$ into
$V$. The quotients act on $\bar W$. The rich quotients number $O_\alpha(n)$ by \cite{toth}. Again
$s^4/n\ll_\alpha m_0^{1/2}s^{5/2}+M_0s^2$ by \cite{aff}, giving the claim.

\begin{proof}[Proof of Proposition~\ref{block}]
Suppose there are $\beta n^2$ true edges \eqref{true} for fixed $\beta>0$, possibly depending on $m$.
Call an edge \emph{true} only if its witness is in $V$ and satisfies the exclusions $z_i\ne x$. We
will impose some of the resulting polynomial equations even on pairs that are not true edges.

\paragraph{Lifting the distance equations.}
Write
\[
 U_z=(|z|^2,z^{(1)},z^{(2)})^{\mathsf T},\quad
 w_p=(1,-2p^{(1)},-2p^{(2)}),\qquad w_{p_i}U_{z_i}=w_{p_i}U_x .
\]
For fixed $A$ solve the first three equations for $U_x$ by noncollinearity. The matrix with rows
$w_{p_i}$ for $i=1,2,3$ has nonzero determinant, equal up to sign to eight times the triangle area.
Its inverse expresses $U_x$ linearly in the lifted coordinates of $B$. All remaining equations and
the paraboloid equation for this solution have degree at most two in the $3m$ lifted coordinates of
$B$.

\paragraph{Restricting the right side.}
Keep right vertices with at least $\beta n/2$ left neighbors, at least $\beta n/2$ vertices. Whenever
a left vertex has a fraction at least $\beta/4$ of the current right set as true neighbors but some
equation fails on the set, restrict to its true neighbors. The span of vectors of monomials of degree
at most two drops in dimension. Indeed the failed equation is a linear functional on these vectors.
It is nonzero on the old span and vanishes on the new one. After at most $\binom{3m+2}2$ restrictions
there remain $\Omega_{\beta,m}(n)$ right vertices with unchanged original degrees. Their total number
of true incidences with the original left family is still at least $\beta n/2$ times the size of this
right set. Since there are at most $n$ left vertices, linearly many left vertices have neighbor
fraction at least $\beta/4$ and equations holding on the entire retained right set. Solutions at
nonedges need not belong to $V$.

\paragraph{Why nine coordinates suffice.}
Fix three such left tuples $A^1,A^2,A^3$ and denote their solved vectors by $X_1,X_2,X_3$.
Concatenate them to form $t\in\R^9$. For every position $i$ we have
\[
  \begin{pmatrix} w_{p_i^1}\\ w_{p_i^2}\\ w_{p_i^3}\end{pmatrix} U_{z_i}
   =\begin{pmatrix}
      w_{p_i^1}X_1\\ w_{p_i^2}X_2\\ w_{p_i^3}X_3
     \end{pmatrix}.
\]
The three pins are distinct by injectivity at position $i$ and noncollinear by hypothesis. Thus every
$U_{z_i}$ is linear in $t$, regardless of how many positions there are. The parameters $t_B$ of
different right tuples are distinct since they recover every target. Substituting the first three
recovered targets back into the first system gives a linear solution $X_A(t)$ for every retained left
tuple.

Impose all remaining distance equations, the paraboloid equation $U^{(1)}=(U^{(2)})^2+(U^{(3)})^2$ on
each recovered vector and solution, and consistency of the three chosen solutions with $t$. All are
polynomials of degree at most two in nine variables. Their span has dimension at most
\[
          1+9+\binom{10}{2}=55 .
\]
Taking a basis gives the same real zero set with complexity independent of $m$. In particular, we do
not impose the many separate exclusions $z_i\ne x$ on that set. We enforce them later only at true
incidences.

A decomposition into connected real analytic semialgebraic cells gives a cell $S$ whose samples carry
$\Omega_{\beta,m}(n^2)$ true edges. Retain $N\ge\gamma n$ left vertices each with at least $\gamma n$
true neighbors there, for some constant $\gamma>0$. The density may depend on $m,\beta$, but the
formula complexity of $S$ does not.

\paragraph{Applying the two algebraic lemmas.}
Write $F_i(t)=z_i$ and $G_A(t)=x$ for the planar projections. Each $F_i$ has image with interior on
$S$. Otherwise elimination puts $\gamma n$ distinct samples in a bounded-degree curve contrary to
\eqref{sparse}. By analytic semialgebraic stratification, interior implies rank two somewhere. No
rank condition on $G_A$ is imposed. Fix $A$ and use the derivative argument after Lemma~\ref{factor}
with $g=G_A$. For each position let $q=p_i$, viewed as a complex number. The identities on $S$ give
\eqref{norm} with $f=F_i$ and $g=G_A$ whether or not a sample is a true neighbor. At most $K_0$
positions are lost per $A$ by distinctness of pins. Now fix $i$ and apply Lemma~\ref{factor} with
$f=F_i$. The exceptional curve removes only $o(n)=o(N)$ left vertices per position by \eqref{sparse}.
Choose $D\ge2$ covering both elimination bounds. The class count $K$, the derivative exception bound
$K_0$ and the quadruple bound $K_4$ of Lemma~\ref{four} are all absolute.

\clearpage\paragraph{Excluding large groups with a common scalar.}
At fixed $i$, constant $h$ gives for each left vertex a prescribed rotation or reflection through
$p_i$ hitting $\gamma n$ distinct inputs. Identity is excluded on true edges. Appendix~A and the
reflection bound discard $o(N)$ such vertices. Fix one nonconstant class, one orientation
and one scalar $\lambda$. Let $H$ be the corresponding set of left vertices. Each
$A\in H$ has at least $\gamma n$ true neighbors.

For each right tuple $B$ incident to $H$ put $z=z_i(B)$. In the direct orientation
the true edges satisfy
\[
 x=q+\mu_B(z-q),\qquad q=p_i(A),\qquad \mu_B=\lambda h(t_B).
\]
The factor is independent of $A\in H$. If a representative of $h$ has zero
denominator at $t_B$, use the ratio from any incident true edge divided by its
scalar. The denominator there is nonzero since $q=z$ would force $x=z$.
Cross multiplication gives agreement at all such edges. In particular $|\mu_B|=1$.

Since $B\mapsto z_i(B)$ is injective, setting $\mu(z_i(B))=\mu_B$ defines
\emph{one assignment on targets}. Extend it arbitrarily by unit values to $V$.
Each true edge gives a triple $(q,z,x)$ with $(x-q)/(z-q)=\mu(z)$ and $x\ne z$.
The triple recovers $A$ from $q$ and $B$ from $z$ by injectivity at position $i$.
The target version of Appendix~A.1 applied once to this assignment gives
\[
 \gamma n |H|\le \#\{(q,z,x)\in V^3:q\ne z,\ x\ne z,\
                 (x-q)/(z-q)=\mu(z)\}=o(n^2).
\]
This estimate is uniform over assignments. It requires no saving for an individual target.

In the conjugate orientation the same evaluation gives
$x=q+\mu_B(\bar z-\bar q)$ with $|\mu_B|=1$. For fixed $B$ the map
$q\mapsto q-\mu_B\bar q$ has real rank one, so there are at most two outputs in $V$.
Each output and $z$ determine at most two pins. Hence $\gamma n|H|\le4n$.
In both orientations $|H|=o(N)$ uniformly, since $N\ge\gamma n$.

\paragraph{Counting the same quadruples twice.}
Choose $m\ge4K_0+4$ sufficiently large in terms of the absolute constants. There are at most
$K_0 N+o(mN)$ discarded incidences of a left vertex with a position. Thus at least $m/2$ positions
each retain at least $N/2$ left vertices. At each there is a nonconstant class of size at least
$N/(3K)$. Choose two members of different scalars, then a third distinct member. The circle through
the three pins forbids only $o(N)$ fourth choices. For each of the first two choices there are
$\gg_K N$ possibilities because the largest scalar group has size $o(N)$. The other two choices also
have $\gg_K N$ possibilities. This gives at least $c_K N^4$ ordered quadruples per position.
Conversely four fixed left vertices fix their four $G_A$. At a counted position all four belong to one class,
so they use a common orientation by Lemma~\ref{factor}. By Lemma~\ref{four} at most $K_4$ center
tuples are possible, each at only one position by distinctness within a tuple. Thus
\[
 (m/2)c_K N^4\le K_4 N^4,
\]
impossible for large fixed $m$. In particular we may take $m>2K_4/c_K$ before $\gamma$ is known.
Replacing $N$ by $\gamma n$ only on the left would destroy this order of choices.
\end{proof}

\clearpage
\subsection{From blocks to monotone lists}
\begin{lem}\label{monotone}
Assume \eqref{sparse} for the degree in Proposition~\ref{block}. Let $P,Z\subset W$ be
ordered sets of pins and targets. Suppose that along $P$ the signs relative to any line
change at most $k$ times after zeros are omitted, for fixed $k$. Suppose also that every
pin sees the targets $z_1,\ldots,z_{|Z|}$ in the same strictly increasing distance order.
Then only $o(n^2)$ entries of $P\times Z$ are partnered, allowing witnesses anywhere in $V$.
\end{lem}
\begin{proof}
For each partnered entry choose exactly one witness $x\in V$ with
$|p-z|=|p-x|>0$ and $x\ne z$.

\paragraph{Two lists for each witness.}
Fix $x$. Strict increase makes the matching target unique at each pin. For a fixed
target $z$, all matching pins lie on the bisector of $x,z$, so at most two are possible.
Place the first occurrence of each target in one list and its second, if present, in a
second list, both in pin order. Within each list the pins are distinct and the targets
are distinct. This construction uses strict increase even when many points of $W$ lie
on a circle about a pin.

\paragraph{Bounding the variation.}
At a matched pin let $i$ be its target index. For each cutoff $j$ we have
\[
       i\le j \quad\Longleftrightarrow\quad |p-x|\le |p-z_j|.
\]
If $x=z_j$ this is constant. Otherwise the right side is a half-plane test. Its truth
value changes at most $k+4$ times on either list, since reinserting the at most two
boundary pins adds at most four changes. A jump from $i$ to $i'$ crosses exactly
$|i-i'|$ cutoffs. Summing over cutoffs bounds the total target-index variation on a
list by $(k+4)|Z|$. Pin indices increase, with variation at most $|P|$. Over the at
most $2n$ lists the combined variation is $O_k(n^2)$.

\paragraph{Applying the block estimate.}
Suppose the total length is at least $c n^2$ along a subsequence, with $c>0$. Split each
list into consecutive disjoint blocks of length $m$ from Proposition~\ref{block}, losing
at most $2n(m-1)$ entries. The span of either index on a block is at most its variation
there. Thus at least half the surviving blocks have both spans bounded by a constant
depending only on $c,k,m$. Among these blocks fix the two vectors of offsets from the
first pin index and the first target index, retaining $\Omega_{c,k,m}(n^2)$ blocks.

Collect the distinct pin tuples and the distinct target tuples separately. At any fixed
position the index determines the initial index and hence the tuple. Also no tuple repeats
a vertex. Every block gives a pair satisfying \eqref{true}, and two blocks cannot give the
same pair because each entry was assigned once. This contradicts Proposition~\ref{block}.
\end{proof}
\clearpage
\section{Separating circular targets}\label{sec:D}
\begin{prop}\label{separation}
For any circle $S$ the number of entries $(p,z)$ with $p\in V$, $z\in V\cap S$, $p\ne z$, and
$|p-z|=|p-x|$ for some $x\in V\setminus S$ is $O(n^{2-\eta})$, with $\eta=1/40970$.
\end{prop}
We count each entry only once. The grouping by nearby indices with a common third parameter is
inspired by Solymosi and Zahl \cite[Sections 2--3]{sz}. We give the argument for this setting.

\paragraph{Unit-modulus functions.}\label{par:unit}
Let $E,G$ be complex linear function spaces of dimension at most $r$ with no product of two nonzero
elements identically zero across the spaces. For fixed $H\ne0$, solutions $fg=H$ give at most
$2^{2r-2}$ proportionality classes of $f$. In $\mathbb P(E)\times\mathbb P(G)$ the condition that the
product belong to the line of $H$ is a linear section in the Segre embedding. It avoids the
hyperplane defined by a linear functional on products nonzero at $H$. Hence the section is finite,
since a positive-dimensional projective variety meets every hyperplane. Its size is at most the
degree of the Segre variety, $\binom{\dim E+\dim G-2}{\dim E-1}\le2^{2r-2}$, by successive linear
sections (or normalize each factor by a generic functional and apply affine B\'ezout to the resulting
quadratics).

For a conjugation-closed space $E$ on a finite sample containing a nowhere-zero function, if nonzero
functions have zero product, restrict to the larger zero set. This keeps at least half the sample and
decreases the dimension. After at most $r-1$ restrictions take $G=E,H=1$. On at least a fraction
$2^{1-r}$ of the sample, all unit-modulus members fall into at most $2^{2r-2}$ proportionality
classes since $f\bar f=1$.

\paragraph{Forbidden complete bipartite graph.}
Normalize $S$ to the unit circle. Let $m=2049$. Join a sequence $P=(p_1,\ldots,p_m)$ of distinct pins
to a sequence $Z=(z_1,\ldots,z_m)$ of distinct on-circle targets if one off-circle $x$ satisfies
\begin{equation}\label{common}
 2p_i\cdot z_i=1-|x|^2+2p_i\cdot x\qquad(1\le i\le m).
\end{equation}
Two left sequences with linearly independent pin vectors at each corresponding position cannot have
$160$ common right sequences with distinct values at every fixed position.

Indeed three pins determine $x$ uniquely by noncollinearity. For each of the two left sequences $a$
view $x_a$ as a function of the right sequence. The six real functions
$1-|x_a|^2,x_a^{(1)},x_a^{(2)}$ span all coordinates of all $z_i$ by solving the two equations at
position $i$. Complexify and apply the preceding argument with $r=6$. At least five right sequences
remain and the functions $z_i$ have at most $1024$ classes. Since $2049>2\cdot1024$, three positions
give fixed unit multiples of one function $u=e^{\ii t}$ taking distinct values on these samples. For
the first left sequence solve their three equations for $x^{(1)},x^{(2)},1-|x|^2$. Each is a
homogeneous linear form in $\cos t,\sin t$. Substituting the first two in the last equates a constant
plus second harmonics with first harmonics. Five distinct angles force identity, since multiplying
the difference by $e^{2\ii t}$ gives a polynomial of degree at most four in $e^{\ii t}$. Thus the
first harmonic vanishes and $|x|=1$, a contradiction.

\begin{proof}[Proof of Proposition~\ref{separation}]
Choose one witness $x$ for every counted entry. Discard the center pin if present at cost at most
$n$. On each line through the origin retain the more productive pin, keeping at least half the
entries. Denote the remaining count by $\delta n^2$. We may assume $\delta n$ exceeds a large
absolute constant.

Split the convex order into $b=\lceil100/\delta\rceil$ consecutive groups of size at most
$\lceil n/b\rceil$. Discard entries with both endpoints in the same group. Omit the origin from the
next angular ordering if it belongs to $V$. Neither a retained pin nor a target on the unit circle is
the origin. Also split direction modulo $\pi$ into $b$ consecutive groups of at most
$\lceil n/b\rceil+2$ points without splitting equal directions. Discard entries in the same direction
group. This costs at most $n(2\lceil n/b\rceil+2)$ altogether. Specify the two convex groups, two
direction groups and the half-turn of each endpoint. One choice retains $\rho n^2$ entries with
$\rho\gg\delta^5$. The two oriented angular ranges have differences avoiding multiples of $\pi$, so
all pins see the circular targets in the same strict distance order by target angle. Their cyclic
angular order agrees with convex order. Cut at an angular seam if necessary, retaining the larger
part.

\paragraph{The two zeros of the bisector test.}
Fix an off-circle witness $x$ and a circular target $z$. For a variable point $y$ define
\begin{equation}\label{signs}
 L_{xz}(y)=|y-x|^2-|y-z|^2=2y\cdot(z-x)+|x|^2-|z|^2.
\end{equation}
The values at $x$ and $z$ are $-|x-z|^2$ and $|x-z|^2$, respectively. Its zero line therefore cuts
the interior of the polygon. Indeed there are interior points arbitrarily near each endpoint, still
of opposite signs. The intersection with the convex polygon is then a nondegenerate segment whose
only boundary points are its two ends. By continuity each boundary arc from $x$ to $z$ contains at
least one zero, hence exactly one. This includes the case when one arc is the edge $xz$ itself.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[line cap=round,line join=round,font=\small]
\foreach \k/\lo/\captiontext in {0/-.85/Diagonal,1/0/Edge}{
 \begin{scope}[shift={({6*\k},0)}]
 \coordinate (X) at (-1.88,0);
 \coordinate (Z) at (1.88,0);
 \coordinate (P) at (0,1.45);
 \coordinate (Q) at (0,\lo);
 \fill[white] (X)--(P)--(Z)--(Q)--cycle;
 \draw[ink,thick] (X)--(P)--(Z)--(Q)--cycle;
 \ifnum\k=0 \draw[steel,dashed] (X)--(Z);\fi
 \draw[ink,densely dotted,thick] (0,-1.06)--(0,1.8);
 \fill[ink] (X) circle[radius=2pt] node[left] {$x$};
 \fill[ink] (Z) circle[radius=2pt] node[right] {$z$};
 \fill[rust] (P) circle[radius=2.6pt] (Q) circle[radius=2.6pt];
 \node[steel] at (-.83,.22) {$-$};
 \node[steel] at (.83,.22) {$+$};
 \node[steel,font=\small] at (0,-1.39) {\captiontext};
 \end{scope}
}
\end{tikzpicture}
\smallcapline{Figure 4.}{The two boundary zeros of $L_{xz}$ are marked. For adjacent vertices one
zero lies on the edge itself. The signs at $x$ and $z$ still force a second zero on the other arc.}
\end{minipage}
\end{center}

\paragraph{Monotone matchings for a fixed witness.}
Split the pin interval at $x$ if necessary. Within each part distinguish whether $x$ or $z$ is
encountered first when going forward from the pins. This gives at most four groups, even if $x$ lies
within the target interval. In a group a pin has at most one target by strict distance order.
Conversely a target has at most one pin since all the pins lie on the same one of the two arcs for
that target.

Now take successive matched pins $p,p'$ in a group, with targets $z,z'$. The forward path from $p$ to
$p'$ crosses neither $x$ nor $z$. Starting at the zero $p$ of $L_{xz}$, the sign at $p'$ is the sign
at the first of $x,z$ ahead. This sign is fixed for the group. The new match gives
\[
 L_{xz}(p')=|p'-z'|^2-|p'-z|^2 .
\]
Thus the common strict distance order fixes the direction of every change from $z$ to $z'$. We have
obtained boundedly many monotone partial matchings for each $x$.

\clearpage\noindent
We now pass from a count of individual entries to a count of sequences satisfying \eqref{common}.
Recall that $m=2049$ is fixed throughout.

\paragraph{Short spans.}
Split each matching in pin order into blocks of length $m$, losing $O(mn)$ entries. If $\rho n=O(m)$
then $\delta^5\ll_m n^{-1}$, which already gives the required saving. Otherwise there are
$\gg\rho n^2/m$ blocks. For each matching, the sum of spans of the blocks in pin order is at most
$n$. The same holds in target order since the matching is monotone, including when it is decreasing.
There are only $O(n)$ matchings. Consequently the sum of the two spans over all blocks is $O(n^2)$.

With $L=\lceil Cm/\rho\rceil$ for a large absolute $C$, at most $O(n^2/L)$ blocks have either span
larger than $L$. This leaves $\gg\rho n^2/m$ blocks with both spans at most $L$. Each gives a
distinct edge in \eqref{common}. Indeed the first three pins determine the common witness $x$ by the
same linear system as before, and each entry was assigned only once.

\paragraph{Fixing the two offset vectors.}
For pin indices $i_1,\ldots,i_m$ and target indices $j_1,\ldots,j_m$, group the surviving blocks by
the two vectors
\[
  (i_2-i_1,\ldots,i_m-i_1),\quad
  (j_2-j_1,\ldots,j_m-j_1).
\]
Each initial index determines the rest of its sequence. Conversely, an index in any fixed position
determines the initial index. In a group each side has at most $n$ sequences, injective in any fixed
position. The directional thinning gives independent corresponding pin vectors for any two left
sequences. By the forbidden graph just proved, right degrees satisfy $\sum\binom d2\le159\binom n2$.
Indeed each pair of left sequences has at most $159$ common right neighbors. If the group has $e$
edges, then $e^2/n\le\sum d^2\le e+318\binom n2$, so $e=O(n^{3/2})$. Each offset vector has $m-1$
entries in $[-L,L]$. Summing over both vectors gives
\[
 \rho n^2\ll_m(2L+1)^{2(m-1)}n^{3/2},
 \qquad \rho^{4m-2}\ll_m n^{-1}.
\]
For the second inequality we used $L\ll_m\rho^{-1}$ to obtain $\rho^{2m-1}\ll_m n^{-1/2}$ and
squared. Finally $\rho\gg\delta^5$, so
\[
        \delta\ll_m n^{-1/[5(4m-2)]}=n^{-1/40970}.
\]
Restoring the discarded center row and the factor of at most two lost on radial lines gives the
asserted entry count.
\end{proof}

\clearpage
\section{Reproducing the extremal counts}\label{sec:E}
\subsection*{Constructing the vertices}
For order $N$ use $z_j=r_j e^{2\pi\ii j/N}$, $0\le j<N$, with radius one at even indices and the
radius of Theorem~\ref{main} at odd indices for even order. For odd order all radii are one. To
reproduce the construction without using a symmetry assumption in the distance calculation, form the
Cartesian coordinates
\[
         X_j=r_j\cos(2\pi j/N),\qquad Y_j=r_j\sin(2\pi j/N).
\]
For pin $i$, sort the $N-1$ values
\[
             (X_i-X_j)^2+(Y_i-Y_j)^2,\quad j\ne i,
\]
and count the distinct values. Rotation by two steps preserves the vertices, so orders with two rings
require only pins $0$ and $1$. In odd order one pin suffices.

\subsection*{Checking the terminal tie exactly}
Opposite directions at a given step agree. For even $N$ put $m=N/2$. On a row ending on the inner
ring the penultimate target is outer. The difference $d_m^2-d_{m-1}^2$ equals
$(s+r)^2-s^2-1-2s\cos(2\pi/N)$, or explicitly
\[
   \begin{cases}
      3r^2-2r\cos(2\pi/N)-1 & (N\equiv0\pmod4),\\
      r^2+2r-1-2\cos(2\pi/N) & (N\equiv2\pmod4).
   \end{cases}
\]
Substitution of the stated radius makes it zero. The comparisons in Section~5 are strict for the
earlier steps in the examples below. In particular the sufficient inequality $(2C-1)(1+C)>1$ holds
for the displayed even orders, where $C=\cos(2\pi/N)$. This gives the table without testing
floating-point equality.

\subsection*{Distances per pin and total}
\begin{center}
\renewcommand{\arraystretch}{1.35}\begin{tabular*}{.85\linewidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
$N$ & Outer pin & Inner pin & Sum\\ \midrule
47 & 23 & --- & 1081\\
48 & 24 & 23 & 1128\\
50 & 24 & 25 & 1225\\
51 & 25 & --- & 1275\\ \bottomrule
\end{tabular*}
\end{center}
For $N=48$ the antipodal target belongs to the pin's own ring. Thus the $24$ inner pins each see $23$
distances, whereas the $24$ outer pins each see $24$. This gives $24(23+24)=1128$. When $N=50$ the
antipodal target lies on the opposite ring, so the outer rows lose one value and the sum is
$25(24+25)=1225$. \par\medskip\noindent The table tests only the displayed constructions. It provides
no bound on $n_0$. The proofs use no data files, enumerative certificates or floating-point
computations.

\clearpage
\section{Isosceles pairs at many vertices}\label{sec:pairs}
Corollary~\ref{many} bounds the number of distinct distances at a positive fraction
of the vertices. We now control how often two targets are at the same distance
from one of these vertices. Throughout this appendix $n\to\infty$ through either parity.

For a pin $p$ and targets $Y\subseteq V$, let $F$ range over the nonempty
positive-distance classes in $Y\setminus\{p\}$. Define
\[
 I_p(Y)=\sum_F\binom{|F|}{2},\qquad I_p=I_p(V),\qquad
 b_n=\frac{n-1}{2},\qquad \Delta=\Delta(V).
\]
Each unordered pair in a class gives one isosceles triangle with designated apex $p$.

\begin{thm}\label{F:many}
There is an absolute $c>0$ such that for all sufficiently large $n$ at least $cn$
vertices $p$ simultaneously satisfy
\[
 I_p\le b_n-c\,\frac{\Delta}{n},\qquad
 D_p\ge\left\lceil b_n+c\,\frac{\Delta}{n}\right\rceil .
\]
\end{thm}
\noindent
For $n=2h$ this gives $I_p\le h-1$ and $D_p\ge h$ at the same vertices.
The sum theorem gives $\Delta\ge0$. Within each class, the loss of distinct
lengths is $|F|-1$, while the pair count is $\binom{|F|}{2}$. Thus
\[
 I_p-(n-1-D_p)=\sum_F\binom{|F|-1}{2}\ge0 .
\]
The first inequality in Theorem~\ref{F:many} therefore implies the second.
The difference matters: one class of size four costs three lengths and contributes
six pairs. Three disjoint doubletons cost the same three lengths but contribute
only three pairs.

\paragraph{Proof strategy.}
Put $L=\sum_{p\in V}(b_n-I_p)_+$, where $u_+=\max(u,0)$.
If the conclusion fails for constants tending to zero, then $L=o(n^2)$.
Our main task is to prove
\[
 L=o(n^2)\quad\Longrightarrow\quad \Delta=o(n^2).
\]
For distances alone, Section~\ref{sec:many} obtains the right side directly by averaging.
For pairs we need to control large distance classes.

\paragraph{Where the additional argument enters.}
Lemma~\ref{F:curve} handles a single target on a curve by following three
positions in a common distance order. Lemma~\ref{F:sparse} rules out a high
pair count on a set sparse on curves, using two successive perpendicular bisectors.
Lemma~\ref{F:stable} combines these estimates with Proposition~\ref{separation}
to give the implication above. Proposition~\ref{grid} then supplies an angular
grid. The last step counts the pairs destroyed and created by edits to that grid.

\clearpage
\subsection{When only one target is restricted}
A record $(p,\{z,x\})$ means $|p-z|=|p-x|>0$ with $z\ne x$.
An entry $(p,z)$ is partnered if some record contains it.

\begin{lem}\label{F:curve}
If every circle contains $o(n)$ vertices, then for each fixed degree $d$, uniformly over real algebraic curves $\Gamma$ of degree
at most $d$, only $o(n^2)$ partnered entries have $z\in\Gamma$. The other target
may lie anywhere in $V$.
\end{lem}

\paragraph{The two-target input.}
For every fixed $D$, the proof of \eqref{two} in Section~\ref{sec:two} gives a set $U$ containing the vertices
on every degree-$\le D$ curve with a fixed positive fraction of the vertices, for all
large $n$. The number of records with both targets in $U$ is $o(n^2)$.
Indeed, we may increase the degree used there to any fixed $D$ before choosing
the two vanishing occupancy thresholds. For a reducible curve we use an irreducible
component containing a positive fraction. The set $U$ includes all such components
simultaneously, even when the curves depend on the pins.

\paragraph{Three positions.}
Suppose there are $\Omega(n^2)$ entries along a subsequence. Pass to one
irreducible component, necessarily neither a line nor a circle. Split its real locus
into boundedly many smooth graph arcs and exceptional points by a generic projection.
On an arc the squared distance to any pin has $O_d(1)$ critical points, by
B\'ezout applied to the equation that the radius is normal to the curve.
For a defining equation $H=0$ the critical points satisfy
\[
 (z_1-p_1)H_{z_2}(z)-(z_2-p_2)H_{z_1}(z)=0 .
\]
An identically vanishing derivative would put the arc on a circle.
Retain one arc carrying $\Omega(n^2)$ entries.

Order its targets by the graph coordinate. Divide the list into a sufficiently large
fixed number of consecutive pieces of nearly equal size. For each pin discard pieces
meeting a critical point, at a total cost below half the retained count. Fix a piece
and one sign of monotonicity carrying $\Omega(n^2)$ entries. Restrict to those pins
and orient the targets so their distances strictly increase for every selected pin.

Choose one partner $x$ per entry. For each $x$ list the matches in convex pin order.
Each pin occurs once at most, each target at most twice by the bisector bound.
Separate first and second occurrences into two lists. For any target cutoff $z_j$,
a match has index at most $j$ exactly when $|p-x|\le |p-z_j|$. This half-plane
test changes truth value a bounded number of times along each list. Thus the total
variation of pin and target indices over all lists is $O(n^2)$, as in the proof of
Lemma~\ref{monotone}. Here we use only the variation estimate: the targets
themselves lie on a fixed curve and need not satisfy \eqref{sparse}.

Split the lists into disjoint consecutive triples, losing $O(n)$ entries. A positive
fraction of the triples have both index spans bounded by a fixed constant, by the
variation bound. Fix the offsets from the first pin and first target. There remain
$\Omega(n^2)$ distinct pairs of triples $A=(p_i)_{i=1}^3$, $B=(z_i)_{i=1}^3$ with
a common partner $x\in V$. Each coordinate is injective across its own family of
triples. Each pair is unique because its first entry was assigned just once.
Call these pairs actual edges of the bipartite graph on the two families. They obey
\[
 |p_i-z_i|=|p_i-x|>0,\qquad z_i\ne x\qquad (i=1,2,3).
\]
The next step extends the equations while keeping track of which edges were actual.

\clearpage
\subsection{A one-dimensional image for the partner}
\paragraph{Extending the equations.}
Use the lift of Appendix~\ref{sec:C}. For a point $z$ with Cartesian coordinates
$z^{(1)},z^{(2)}$ put $U_z=(|z|^2,z^{(1)},z^{(2)})^{\mathsf T}$ and
$w_p=(1,-2p^{(1)},-2p^{(2)})$. For a fixed triple $A$ the equations
\[
 \begin{pmatrix}w_{p_1}\\w_{p_2}\\w_{p_3}\end{pmatrix}U_x
   =\begin{pmatrix}w_{p_1}U_{z_1}\\w_{p_2}U_{z_2}\\w_{p_3}U_{z_3}\end{pmatrix}
\]
recover $U_x$ linearly from the nine coordinates
of the lifted triple $B$, since the pins are noncollinear. Write $G_A$ for the two
recovered planar coordinates. The condition that the recovered lift lie on the
paraboloid is a single quadratic equation $Q_A=0$.

Keep right triples with at least $\beta n$ actual neighbors, for a fixed small
$\beta>0$. There are $\Omega(n)$ of them. If a left triple meets at least a
$\beta/2$ fraction of the current list but its equation fails somewhere on the list,
restrict to its actual neighbors. The span of the vectors of monomials of degree
at most two drops each time, so there are at most 55 restrictions. The failed quadratic vanishes on the new list and is nonzero somewhere on the old one. Each surviving
right triple retains its original degree. By averaging, $\Omega(n)$ left triples
have a $\beta/2$ fraction of neighbors and their equations hold on the whole list.

Impose these equations using a basis, together with the three lift conditions
and membership of all three targets in $\Gamma$. A bounded-complexity decomposition
into connected real analytic semialgebraic cells gives a cell carrying $\Omega(n^2)$
actual edges. Retain $\Omega(n)$ left triples with $\Omega(n)$ actual neighbors
there. On the cell the three projections $F_i=z_i$ and every retained $G_A$ obey
$|G_A-p_i|=|F_i-p_i|$. Only actual edges require $G_A\in V$.

\paragraph{Why the cell is a curve.}
Each $F_i$ takes linearly many distinct values. If the cell has dimension at least
two, then $F_1$ has rank one on some open patch: it is nonconstant and its
image lies on a curve. The constant rank theorem gives a positive-dimensional
local fiber there. On an analytic arc in this fiber some $F_j$ varies, since the
three projections together determine the lifted triple. Along it $G_A$ moves on a circle about $p_1$ for each retained $A$.
It cannot be constant, since $F_j$ would then trace a circle or a point.

In complex coordinates the functions $(G_A-p_1)/|F_1-p_1|$ thus have unit modulus
and belong to the complex span of $1$ and the nine lifted coordinates, since the denominator is constant along the arc. Analytic
functions on an interval have no zero divisors. The unit-modulus argument of
Appendix~\ref{sec:D} gives boundedly many proportionality classes. Choose three triples
in one class. For these, $G_A=p_1+a_A u$ with a common nonconstant $|u|=1$.
Hence $|F_j-p_j|^2=|G_A-p_j|^2$ lies in the real span of $1,\Re u,\Im u$.
The three distinct pins at position $j$ recover $F_j$ and $|F_j|^2$ in that span.
Write $u=e^{\ii t}$ and $F_j=v+b\cos t+c\sin t$. The second harmonics of
$|F_j|^2$ must vanish on an interval, so
\[
 \tfrac12(|b|^2-|c|^2)\cos(2t)+(b\cdot c)\sin(2t)\equiv0 .
\]
Thus $b,c$ are orthogonal and of equal length. The nonconstant image of $F_j$
lies on a circle, impossible for the chosen irreducible component.

Consequently each $G_A$ has image in a curve of uniformly bounded degree by
semialgebraic elimination. At actual neighbors the outputs are distinct by strict
order at $p_1$. Each such curve therefore has a component carrying linearly many
outputs. Keep these outputs for each $A$. Both targets at position one now lie
on curves containing a positive fraction of $V$. Distinct actual edges give distinct
first entries, so this supplies $\Omega(n^2)$ entries and hence $\Omega(n^2)$
records, contradicting \eqref{two} for the resulting fixed degree.
This proves Lemma~\ref{F:curve}. \hfill$\square$

\clearpage
\subsection{Counting pairs on a sparse set}\label{F:tail}
\paragraph{From entries to records.}
Fix a subset of pins and a common target set in $V$. Let $M_*$ be the size
of the largest positive-distance class in the resulting table. The number of classes of size at least $k\ge3$ is
$O(n^2/k^3+n/k)$. Indeed, join cyclic neighbors on each of the $\ell$ corresponding
circles. Each edge occurs at most twice by the bisector bound. Keeping one copy
gives a simple graph with $e\ge k\ell/2$ edges and crossing number $O(\ell^2)$,
since distinct circles intersect at most twice. The drawing can be perturbed at
multiple intersections, counting crossings pairwise. If $e\ge4n$, the crossing
number is at least $e^3/(64n^2)$: in a minimum drawing adjacent edges need not
cross, and sampling vertices with probability $4n/e$ in the planar bound
$e'\le3n'+\mathrm{cr}'$ gives the estimate. More explicitly, writing
$\lambda=4n/e$ and denoting the crossing number by $X$, we obtain
\[
 \lambda^2e\le 3\lambda n+\lambda^4 X,\qquad
 X\ge\frac{\lambda^2e-3\lambda n}{\lambda^4}=\frac{e^3}{64n^2}.
\]
Here a crossing in the minimum drawing uses four distinct endpoints.
Combining this with $e\ge k\ell/2$ gives $\ell=O(n^2/k^3)$.
In the case $e<4n$ we have $\ell<8n/k$.

Summing over dyadic sizes above $K\ge 3$ bounds the corresponding records by
\[
 \sum_{j\ge0:\ 2^jK\le M_*} O\left(\frac{n^2}{2^jK}+n\,2^jK\right)=O(n^2/K+nM_*).
\] Thus if $M_*=o(n)$, records touching $o(n^2)$ specified
pin-target entries number $o(n^2)$: the smaller classes cost at most $K$ per
entry, then let $K$ tend to infinity. In general we can omit $o(n)$ pins to
achieve $M_*=o(n)$ by taking $k=\lceil n^{3/4}\rceil$ in the class bound.

\begin{lem}\label{F:sparse}
Let $S$ be a sequence of strictly convex sets of size $s\to\infty$, with $o(s)$
points uniformly on curves of each fixed degree. Then
$\sum_{p\in S}I_p(S)\ge s^2/2-o(s^2)$ is impossible.
\end{lem}

\paragraph{Pairs with two pins.}
Suppose a positive fraction of pairs $\{z,x\}$ have two pins $p,q$.
Their bisector cuts the chord at its midpoint, and cuts the polygon boundary at
$p,q$. The two pins lie on different arcs from $z$ to $x$ since the signed
distance to the bisector changes sign on each. Thus the four roles alternate.
For a sufficiently large fixed $K$ we still have $\Omega(s^2)$ such pairs when
both classes have size at most $K$, by the previous estimate.
Any adjacent roles (one pin and one target) specify at most $K-1$ configurations,
as the second pin is then forced by the other target.

Lift the angles of the counterclockwise outgoing edges in cyclic order through
one turn. Sort their residues modulo $\pi/2$ into consecutive groups of at most
$\xi s+4$ vertices without splitting ties, using $O(1/\xi)$ groups. Each residue
occurs at most four times. Removing configurations with adjacent roles in a common
group costs $O(K\xi s^2+Ks)$. Indeed there are $O(\xi s^2+s)$ pairs of vertices sharing a group, and we only need the four adjacent role pairs. Take $\xi>0$ small and fixed. Among the four
successive angle gaps one is now strictly less than $\pi/2$, since equality
of all four would repeat a residue.

\clearpage
\subsection{Two successive bisectors}
\paragraph{A common distance order.}
Fix the roles at this short gap, their quadrants and their residue groups for a
positive fraction of the remaining configurations. Each quadrant-group intersection
is a consecutive arc. The gap stays below $\pi/2$ for every choice from the two
arcs: within a quadrant this is automatic, and across a quadrant boundary the
residue order is fixed. The two arcs are disjoint. If the pin comes first,
all edges from the pin through the target arc lie in an angular interval of width
less than $\pi/2$. Their pairwise dot products are positive, so distance increases
strictly as we move forward through the targets. If the pin comes last, traverse
the intervening edges backwards, obtaining the same conclusion in reverse order.

There are $\Omega(s^2)$ distinct partnered entries between these arcs by the
bounded multiplicity above. This contradicts Lemma~\ref{monotone} with the pins in convex order and both lists in $S$.
Hence only $o(s^2)$ pairs have two pins. If the inequality in Lemma~\ref{F:sparse}
held, only $o(s^2)$ pairs would have no pin either, since the number of records is
$\binom{s}{2}$ plus the number with two pins minus the number with none.

\paragraph{Keeping a common normal at each vertex.}
Fix $0<\eps<\pi/10$. At $z$ let $\nu_z$ be the inward normal to its outgoing
edge in $S$. The proof of \eqref{normal} in Section~\ref{sec:normal} applies with the entire sparse set as both
lists. Except at $o(s^2)$ partnered entries, $\angle(p-z,\nu_z)<\eps$.
The record estimate in Appendix~\ref{F:tail} shows that $o(s^2)$ records fail this
test at either target. Call the other records good.

Let $E$ be the set of target pairs having a good record. It misses $o(s^2)$
pairs. Let $E'$ consist of pairs with a good witness such that both legs of the
isosceles triangle belong to $E$. It too misses $o(s^2)$ pairs, since records
using a missing leg touch a specified set of $o(s^2)$ entries. Repeating this
argument, choose a good record $(p,\{z,x\})$ with $\{p,z\}\in E'$. For $\{p,z\}$ choose a good witness $q$ with $\{z,q\},\{p,q\}\in E$, and good witnesses $r,w$
for these last two pairs, respectively.

The following table lists the uses of the normal condition. Each row fixes a
pin and two targets. The last column gives the rays that must be close to the
respective inward normals at those targets.
\begin{center}
\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{.88\linewidth}{@{\extracolsep{\fill}}cccl@{}}
\toprule
Pin & Targets & Equal lengths & Rays at the targets\\ \midrule
$p$ & $z,x$ & $pz=px$ & $zp,\ xp$\\
$q$ & $p,z$ & $qp=qz$ & $pq,\ zq$\\
$r$ & $z,q$ & $rz=rq$ & $zr,\ qr$\\
$w$ & $p,q$ & $wp=wq$ & $pw,\ qw$\\ \bottomrule
\end{tabular*}
\end{center}
\paragraph{Incompatible angles.}
At $z$, the rays to $p$ and $q$ are within $2\eps$ of each other. Since
$|q-z|=|q-p|$, we have $\angle zqp>\pi-4\eps$.
At $z$ the rays to $q,r$ are also within $2\eps$, so
$\angle zqr=\angle qzr<2\eps$ by $|r-z|=|r-q|$.
Likewise $\angle wqp<2\eps$ by the comparison at $p$. Both rays from $q$ to
$r,w$ are within $\eps$ of $\nu_q$. Thus
\[
 \pi-4\eps<\angle zqp
 \le \angle zqr+\angle(r-q,w-q)+\angle wqp<6\eps ,
\]
a contradiction. The final estimate is the triangle inequality for angular distance on the unit circle. The two later witnesses need not be distinct. The direction angle in the middle may be zero.
This proves Lemma~\ref{F:sparse}. \hfill$\square$

\clearpage
\subsection{From small pair deficits to a grid}
\begin{lem}\label{F:stable}
If $L=o(n^2)$ then $\Delta=o(n^2)$. Along a subsequence there is an angular grid
$G$ of the type in Proposition~\ref{grid} with $|V\triangle G|=o(n)$.
\end{lem}
\begin{proof}
Apply the removal procedure of Section~\ref{sec:con}. Repeatedly remove all remaining points
on a circle with at least $n^{1-\alpha}$ remaining points, with
$0<\alpha<1/40970$. Denote the disjoint groups by $C_i$ and the remainder by
$R$, $r=|R|$. Each later target is off each earlier circle. Omit from the pins
the at most $n^\alpha$ circle centers and the $o(n)$ pins with a class of size
at least $n^{3/4}$. Call the remaining pins $P$.

By Proposition~\ref{separation}, at most $O(n^{2+\alpha-1/40970})$
entries from earlier circles have a partner in a later group, including $R$.
By Appendix~\ref{F:tail} these account for $o(n^2)$ records on $P$. Within $C_i$ every pin in
$P$ sees classes of size at most two, so $I_p(C_i)\le |C_i|/2$. Write $I_p(R)$
for the count using only targets in $R$. It follows that
\[
 \sum_{p\in V}\big(r/2-I_p(R)\big)_+\le L+n/2+o(n^2)=o(n^2).
\]
Indeed the omitted pins cost $o(n^2)$ in positive parts and each retained pin
costs at most its original deficit plus $1/2$ and its cross-group records.

Suppose $r=\Omega(n)$ on a subsequence. Then the largest circle in $R$ has
$o(r)$ points. Apply Lemma~\ref{F:curve} inside $R$. Choose integers $d_r\to\infty$
so slowly that each curve of degree at most $d_r$ contributes at most
$r^2/d_r^2$ partnered entries as targets in the original $R$ table. This follows
by choosing increasing thresholds for each fixed integer degree. Repeatedly
remove the remaining points on any such curve with at least $r/d_r$ remaining
points. There are at most $d_r$ removals. The resulting set $S$, of size $s$,
loses only $o(r^2)$ records over pins in $R$ by Appendix~\ref{F:tail}. Thus
\[
 \sum_{p\in R}\big(r/2-I_p(S)\big)_+=o(r^2),\qquad
 s(s-1)\ge\sum_{p\in R} I_p(S)\ge r^2/2-o(r^2).
\]
The upper bound uses two pins per pair. Hence $s=\Omega(r)$ and $S$ is sparse
at every fixed degree. Restricting the positive-part estimate to $S$ gives
$\sum_{p\in S}I_p(S)\ge sr/2-o(s^2)\ge s^2/2-o(s^2)$, contrary to Lemma~\ref{F:sparse}.

Therefore $r=o(n)$. All records within $R$ cost at most $r(r-1)$ across all pins.
On $P$, within-circle pairs each cost a distinct lost entry because each internal
class has size at most two. Merging groups only increases that loss. Consequently
\[
 \sum_p(n-1-D_p)\ge\sum_{p\in P,i}I_p(C_i)
 \ge |P|b_n-L-o(n^2)=n^2/2-o(n^2).
\]
Thus $\Delta\le o(n^2)$. Proposition~\ref{circles} supplies the lower bound, and Proposition~\ref{grid} gives the grid.
\end{proof}

\clearpage
\subsection{The gain at individual vertices}
\begin{proof}[Proof of Theorem~\ref{F:many}]
Suppose there are counterexamples with $c=1/j$ and $n\ge j\to\infty$.
Fewer than $n/j$ pins have $b_n-I_p\ge\Delta/(jn)$, since this alone implies
the distance condition. Hence $L\le nb_n/j+\Delta/j=o(n^2)$, using
$0\le\Delta\le nb_n$ for large $n$. Lemma~\ref{F:stable} supplies a subsequence
and a grid $G$. Put
\[
 N=|G|,\quad K=V\cap G,\quad a=|V\setminus G|,\quad
 b=|G\setminus V|,\quad t=a+b=o(n).
\]
The model is a regular $N$-gon or an even angular grid with alternating radii
$1,\rho$ and $\cos(2\pi/N)<\rho<1$ after a similarity.

\paragraph{Ordinary rows.}
By the full-row computation in Section~\ref{sec:edits} at least $N/2$ grid pins have only
symmetric pairs of equal-step targets, with a lone antipode for even $N$.
Call these rows ordinary. For them
$I_p(G)=\lfloor(N-1)/2\rfloor$. In every grid row the largest class has size
at most three. If $t=0$, then $\Delta\le n/2$ for even $n$, with ordinary deficit
$1/2$, and $\Delta=0$ for odd $n$. Either case contradicts the proposed sequence.

\paragraph{Deletions and insertions.}
Take $t\ge1$. At an ordinary retained pin, deleting $b$ targets destroys at
least $b-e_p$ pairs, where $e_p$ counts deleted antipodes and pairs of deleted
partners. In total $\sum e_p\le b+2\binom b2=b^2$, since two specified holes have
at most two pins on their bisector. Write $f_p$ for pairs added by insertions.
Each inserted target collides with a grid length at $O(N^{2/3})$ retained pins
by Section~\ref{sec:edits} and creates at most three old--new pairs there. Two new targets
share a length at most twice. Thus over ordinary retained pins
\[
 \sum_p(e_p+f_p)\le b^2+O(aN^{2/3})+a(a-1)=o(nt).
\]
Since $n=N-b+a$, at each such pin
\[
 I_p(V)\le (N-1)/2-b+e_p+f_p=b_n-t/2+e_p+f_p .
\]
All but $o(n)$ of these pins therefore have $b_n-I_p(V)\ge t/4$.

\paragraph{Comparison with the sum.}
The last estimate in the proof of Corollary~\ref{many} gives
$\Delta\le 3nt/2$ for $t\ge1$. Thus $t/4\ge\Delta/(6n)$.
At least $n/2-o(n)$ pins have deficit at least $\Delta/(6n)$, contradicting the
choice of sequence. This supplies an absolute $c$ by contradiction. The value
$1/6$ applies only on this near-grid subsequence.
\end{proof}
\paragraph{An equality example.}
In the $48$-vertex construction of Appendix~\ref{sec:E}, the $24$ outer pins
each have $23$ doubletons and one singleton. Their counts are $I_p=23$ and
$D_p=24$. Each inner pin has $22$ doubletons and one triple, so $I_p=25$
and $D_p=23$. Thus exactly half the vertices meet both inequalities at
$\Delta=0$. The same count with $n=2h$ gives $I_p=h-1$ and $I_p=h+1$
on the two halves of every sufficiently large even equality model.
Consequently no universal proportion above one half is possible.
\par\medskip
\noindent\textit{Scope.} This positive-proportion argument gives neither a numerical value of $c$ nor an explicit order threshold. The question for all orders remains open in this manuscript.

\clearpage
\section{Restrictions on a possible counterexample}\label{sec:G}
\noindent\textit{Status.} Appendices G and H present additional arguments for independent review.
Neither enters the proof of the asymptotic results or the single-vertex threshold calculation.

\subsection{Targets with frequent partners}
Let $V$ consist of $n=2m\ge6$ vertices in strictly convex position. Suppose every vertex determines at most $m-1$ distinct positive distances. Let $H$ consist of targets that share a distance with another target at more than $m$ observers. Write $h=|H|$ and let $d_p$ count distinct positive distances from $p$ to $H$.

Each target outside $H$ occupies a singleton class at least $m-1$ times. Subtracting these disjoint classes from the total gives $A=\sum_p d_p\le h(m-1)$. If $H$ were empty, these singleton classes would exhaust all classes, impossible since each observer sees $2m-1$ targets.

For each positive distance class meeting $H$, write $a$ for its occupancy in $H$. Put $R=\sum(a-2)(a-3)/2$ and $W=h(h-1)-\sum\binom a2$. The first is nonnegative by integrality. The second counts missing witnesses because a perpendicular bisector contains at most two vertices. Expanding and using $\sum a=h(n-1)$ gives

$$
h(h-m-2)=W+R+3(h(m-1)-A).
$$

Thus $h\ge m+2$. At equality at least $2h-n$ polygon edges have both endpoints in $H$. The bisector of each crosses the boundary at the edge midpoint, losing one possible vertex witness. Thus $W>0$, a contradiction. In particular $h\ge m+3$ and $Z=h(n-1)-2A\ge h$.

\subsection{A proposed circle exclusion}

\noindent For any strictly convex $V$ and subset $H$ with $h>n/2$, $h\ge3$ and $Z\ge h$, we propose that every circle misses more than $10^{-7}h$ targets of $H$. Here $Z$ uses the same positive-distance convention. Explicitly,
\[
 Z=\sum_{p\in V}\big(h-\mathbf1_{p\in H}-2d_p\big).
\]
Each class of $j$ targets contributes $j-2$. The majority set above meets the hypotheses. We have no converse concentration theorem.

\paragraph{Reflection and rotation.} Normalize the circle to unit radius. Suppose it misses $t\le10^{-7}h$ targets. If $t=0$, each observer other than the center has at most two targets per distance, and the center contributes at most $h-2$ to $Z$. Thus $t\ge1$ and $h\ge10^7$. Write $E$ for the $a=h-t$ retained angles. At a noncentral observer let $l_p$ count singleton classes restricted to $E$, omitting the observer itself. Its contribution to $Z$ is at most $t-l_p$. Allowing $h$ for a possible center yields $\sum l_p\le nt$.

Take $\delta=10^{-6}$. All but at most $0.2h+1$ observers are noncentral with $l_p\le\delta h$. Each such good direction $\theta$ reflects all but $\delta h$ members of $E$ back into $E$. Let $D$ be the good doubled directions modulo $2\pi$ and $B=D-D$. Each diameter line contains at most two vertices, so $|B|\ge|D|>0.399h$. Following Section~\ref{sec:grid} of the manuscript, a shift in $jB$ loses at most $2j\delta h$ points by composition. Counting all ordered differences gives $|9B|\le a^2/(a-18\delta h)<1.00002h$. In a shortest sum of at least nine terms from $B$, the prefixes of lengths 0, 3 and 6 have disjoint translates of $B$, since any intersection shortens the sum. These translates lie in $9B$, contradicting the size bound. Hence $Q=8B$ is the entire generated subgroup, cyclic of order $q$.

\par For coset occupancies $f$, averaging losses over $Q$ gives $\sum f(q-f)/q\le16\delta h$. Filling majority cosets and emptying the others changes at most $32\delta h$ positions. One or two cosets remain since $q>0.399h$. Each contains a good retained observer, as $q-32\delta h>0.2h+1$. Their doubled angles agree modulo $Q$. Since the quotient circle has just one nonzero element of order two, two distinct retained cosets differ by a half step. The resulting regular grid $G$ has $N=q$ or $2q$ positions with $0.99996h<N<1.00004h$. All good directions belong to a translate of the mesh $\pi/q$ and their reflections preserve $G$.

\paragraph{Radial control.} Let $K=H\cap G$ and $u=h-|K|\le0.000033h$. The largest gap of $K$ is at most $\gamma=(32\delta h+1)2\pi/N<0.00025$. Its hull contains the disk of radius $\cos(\gamma/2)$. For a vertex in a gap starting at $A$, take the chord from the predecessor of $A$ to $A$. The vertex is on its inner side by convex order, and its direction is within $3\gamma/2$ of the outward normal. Thus all vertex radii satisfy $\cos(\gamma/2)\le r\le1/\cos(3\gamma/2)$ and $|r-1|<10^{-7}$. Each ray contains at most one vertex. The reciprocal radial function is 2-Lipschitz in angle, being the maximum of scalar products with unit edge normals divided by the corresponding supporting distances from the origin.

\paragraph{Local coincidences.} Fix $x=(b,\phi)$ in polar coordinates in $H\setminus K$. Count observers where its distance equals a positive distance to $K$. If $b=1$, reflection excludes every good observer. Otherwise discard the bad observers and those good directions with $|\sin(\theta-\phi)|<0.1$. The latter cost at most $4\arcsin(0.1)N/\pi+2$ directions. Divide the two remaining arcs into at most $N/16+2$ intervals of length at most $32\pi/N$.

At a coincidence write $\alpha=\theta-\phi$. The unsigned angle $v$ between the observer and the grid target satisfies

$$
\cos v=b\cos\alpha+(1-b^2)/(2r).
$$

By reflection $z=\theta-\operatorname{sgn}(\sin\alpha)v$ is also a grid angle. On each interval take a continuous lift of the angles. Between two hits in one interval interpolate $1/r$ linearly. Its slope has magnitude at most 2. The cosine differs from $\cos\alpha$ by less than $3\cdot10^{-7}$, hence $\sin v>0.099$. Differentiating and using the difference of squares gives

$$
|z'|\le(6\cdot10^{-7}/0.099+|b-1|+|1-b^2|)/0.099<0.001.
$$

Consequently the two lifted grid angles differ by less than one mesh step and coincide modulo a revolution. All hits in this interval lie on the perpendicular bisector of $x$ and one fixed grid point. The point need not be retained. Reflection in the observer's radial line preserves its distance to the observer, and $b\ne1$ ensures that it differs from $x$. There are at most two. The total is bounded by $0.2h+1+4\arcsin(0.1)N/\pi+2+2(N/16+2)<0.46h$.

\paragraph{Summation.} The excess for $K$ alone is nonpositive. Each new positive entry initially costs one unit of excess, with two units restored for each entry sharing a retained length. Other savings are at most two units per equal pair per observer, each pair having at most two observers. Thus

$$
Z\le-u(n-1)+0.92hu+4\binom u2\le0,
$$

contrary to the hypothesis.

\clearpage
\section{Finite stability and reconstruction}\label{sec:H}
\subsection{Two counts in cyclic order}
Write $P_0,\ldots,P_{n-1}$ counterclockwise, with $n=2m\ge80$, and take indices modulo $n$.
In row $i$, step $j$ consists of the targets $i\pm j$ for $1\le j\le m$,
with the last target taken once. Let $M$ count the steps over all rows
whose two distances differ. If a length occurs at $k$ distinct steps
of a row, charge $k-1$ to $C$. Summing first within steps and then
identifying lengths across steps gives
\[
 S=\sum_i D_i=nm+M-C.
\]
\begin{prop}[Proposed finite criterion]
If $M<n^2/40$ or $C\le n^2/40+n/2$, then $S\ge\binom n2$.
Consequently a counterexample to Problem~982 in this range requires
both $M\ge n^2/40$ and $C\ge n^2/40+n$.
\end{prop}
The identity handles $M\ge n^2/40$ under the second condition.
We prove the remaining case in three steps.

\paragraph{From two reflections to a rotation.}
Let $R_i$ reflect in the line through $P_i,P_{i+m}$.
Write $e_i$ for the number of indices $j$ with $R_iP_j\ne P_{2i-j}$.
The two fixed indices are automatic. For any other pair of mirror indices,
equalities at both pins determine the perpendicular bisector.
Each split affects two indices and two choices of axis label, so
$\sum e_i\le4M$.

For each $k$ modulo $m$ choose $i$ with $e_i+e_{i+k}\le b=8M/n<n/5$.
Then $S_k=R_{i+k}R_i$ sends $P_j$ to $P_{j+2k}$ except at most $b$ times.
The maps $S_kS_l$ and $S_{k+l}$ agree on at least $n-3b$ vertices,
so they agree everywhere. Only $S_0$ is the identity, since any other
shift moves every index. Thus $S_1$ is a rotation of order $m$ about a point $O$.

\paragraph{Recovering the two orbits.}
In each parity choose a base $a$ and put $Q_{a+2k}=S_kP_a$.
Averaging over the $m$ bases of each parity and adding the two averages
gives at most $\sum_k b/m=b$ mismatches. The best choices therefore have
$t\le b$ mismatches in total. Each orbit contains at least two correct
points, so neither radius vanishes.

Write the rotation angle $2\pi q/m$ with $1\le q<m$. In the better parity
there are $u\le t/2<m/5$ errors. At least $m-2u$ consecutive pairs survive.
Their forward arcs on the orbit circle are disjoint by convex order and each
uses $q$ grid steps. Thus $q(m-2u)\le m$, forcing $q=1$.

\clearpage
\paragraph{Aligning the phases.}
Choose $i$ with $e_i\le4M/n$. The reflection sends $Q_j$ to $Q_{2i-j}$
at more than $n/2$ indices, since at most $e_i+2t$ fail. Both parities
occur and one contributes at least three points. Their circle determines
$O$, so $R_i$ fixes $O$. On either orbit one correct image now suffices
because reflection conjugates a rotation to its inverse.

Put $\delta=2\pi/n$. The angles of $Q_j$ have form $j\delta+\alpha$
or $j\delta+\beta$ according to parity. The common axis gives
$\alpha=\beta\bmod\pi$. The surviving even orbit has maximum gap
at most $(t+1)2\pi/m<\pi$, so $O$ is interior and polar order agrees
with boundary order. Some even--odd--even triple survives since $2t<m$.
Its middle ray rules out a phase shift of $\pi$. A surviving triple
with the smaller radius in the middle similarly puts that point beyond
the chord of its neighbors. After scaling, the radii are $1$ and
$r$ with $\cos\delta<r\le1$.

\paragraph{Reducing the mismatch count.}
For a changed index $x$, exclude pins $x,x+m$, the $t$ changed pins,
and pins whose opposite target $2i-x$ is changed and differs from $x$.
There are at most $2+t+2(t-1)=3t$ exclusions. An unsplit step at a
remaining pin places it on the bisector of $P_x,Q_x$, possible at most twice.
Every counted split has just one changed target. Hence
\[
 M\ge t(n-3t-2).
\]
The concave right side exceeds $n^2/40$ at both $n/32$ and $n/5$
for $n\ge80$. Thus $t<n/32$. As sets, the template and the polygon
differ by $d\le t$ deletions and $d$ insertions. In particular $d+1\le n/24$,
using $d\le2$ below 96.

\subsection{The angular estimate}
We give the part of Puniru's inserted-point argument \cite[Chapter 7]{puniru}
needed here, with the gap condition explicit. Take $d\ge1$ and put
$\Gamma=(d+1)\delta\le\pi/12$, $c=\cos\delta$. The retained rays leave
gaps at most $\Gamma$. Their convex hull contains the disk of radius
$c\cos(\Gamma/2)$ by projection in each direction. An inserted point
has radius $\rho$ greater than this bound. Take its nearest retained ray,
at separation $\alpha\le\Gamma/2$, and the next retained ray on the
opposite side of that ray, at separation $\psi\in[\delta,\Gamma]$ from it.
The inserted point is on the inner side of the chord through those retained
points. With the nearer ray at zero and the other at $-\psi$, their radii
$R,T$ give
\[
 \rho^{-1}>
 \frac{\sin(\psi+\alpha)}{R\sin\psi}
 -\frac{\sin\alpha}{T\sin\psi}
 \ge\cos\alpha-\sin\alpha\,\frac{\sec\delta-\cos\psi}{\sin\psi}.
\]

\clearpage
The quotient increases with $\psi$ since its derivative is
$(1-\sec\delta\cos\psi)/\sin^2\psi$. Hence
\[
 \rho^{-1}>\frac{1+2\cos\Gamma-\sec\delta}{2\cos(\Gamma/2)}.
\]
The numerator exceeds $15/8$ since $\delta\le\pi/40$. Thus $\rho<16/15$.
For a template radius $s\in[c,1]$ we have $|\rho-s|\le6\Gamma^2/5$.
Indeed, subtracting $c$ from the upper bound for $\rho$ gives numerator
$2(\cos(\Gamma/2)-\cos\Gamma)+(1-c)(1+2\cos\Gamma)$,
at most $(3/4+3/2)\Gamma^2$. The lower bound follows from
$1-c\cos(\Gamma/2)\le5\Gamma^2/8$.

Suppose a retained pin of radius $a$ sees an insertion and a template
point at equal distance. Reflect the latter about the pin's radial line
if needed to put both targets on the same side. This preserves the template.
For their angular separation $\beta$, the absolute difference of the cosines
of the two unsigned angles from the pin ray is at least $1-\cos\beta$
by the sine product identity. The cosine law now gives
\[
 1-\cos\beta\le\frac{(s+\rho+2a)|s-\rho|}{2as}<2.7\Gamma^2 .
\]
Since $1-\cos(5\Gamma/2)>3\Gamma^2$ by the fourth-order Taylor bound,
the reflected candidates lie in an open arc of length $5\Gamma$.
It contains at most $5(d+1)$ positions. Each candidate and the insertion
have at most two bisector witnesses. Thus at most $10(d+1)$ retained
pins per insertion lose a new length to a template length.

\paragraph{Completing the finite criterion.}
In the full template steps $1,\ldots,m-1$ have strictly increasing lengths.
Indeed for a pin of radius $a$, the squared length
$L_s(j)^2=a^2+s^2-2as\cos(j\delta)$ increases weakly with $s\in[c,1]$
for $j\ge1$, and
\[
 L_c(j)^2-L_1(j-1)^2=\sin\delta\,(2a\sin(j\delta)-\sin\delta)>0
 \qquad(1\le j<m).
\]
Step $m$ exceeds $m-2$ by equal target radii. It can tie only with
$m-1$, and only when the last target is on the inner orbit.
Thus at least half the rows have $m$ lengths and the rest have at least $m-1$.
This proves the bound if $d=0$.

Deleting rows costs at most $dm$. In surviving rows at most $2d$
singleton lengths disappear, since a singleton target lies on the pin diameter.
Each lost nonsingleton length consumes a deleted pair, costing at most
$2\binom d2$ in total. Inserting targets adds at least
$d(n-d)-10d(d+1)-2\binom d2$ lengths there. Each new pin sees
at least $(n-d)/4$ lengths on the retained set by intersection with
two circles centered at $O$, which is interior. Altogether
\[
 S-\binom n2\ge d(3n-53d-40)/4>0.
\]

\clearpage
\subsection{Recovering gaps from equality data}
Assume an even template of unknown size $N\ge80$ as above, with
$d<N/32$ missing positions and $e\le N/24$ added points.
The input consists of cyclic order and the partition of each row by
equal positive lengths. Labels may be renamed independently in each row.
We seek the retained points and the number of vacant positions between
successive retained points, up to a choice of origin.

\paragraph{Identifying retained targets.}
Put $r=N-d$. A retained target has a partner at no fewer than $r-2-2d$
pins, excluding itself, its opposite and up to two pins per missing mirror.
This exceeds $(r+e)/2$. For an insertion the angular estimate applies
also when $d=0$ (the same calculation with $\Gamma=2\pi/N$).
At most $10(d+1)$ retained pins supply an old partner. Other insertions
supply at most $2(e-1)$ more, and there are at most $e-1$ other new pins.
The total is at most $10d+3e+7<(r+e)/2$. Indeed $21d+5e+14<N$
by the stated bounds for $N\ge104$. Below 96 use $d\le2,e\le3$.
At 96 use $d\le2,e\le4$, and from 98 through 102 use $d\le3,e\le4$.
Thus the majority test in Appendix~\ref{sec:G} recovers the retained set.

\paragraph{Recovering the lengths.}
Restrict all retained rows to retained targets. In two-element classes
call the targets partners. A fixed target has the correct mirror partner
except in at most $2d+4$ rows. These exceptions allow its own row,
the opposite row, the two rows adjacent to the opposite, and rows with
a missing mirror. The last-step tie described above is covered by these exclusions.

For consecutive retained targets $a,b$, each retained pin votes using
the forward arc from the partner of $b$ to the partner of $a$.
Abstain if either is unavailable. All majorities are taken over all $r$ pins.
\begin{enumerate}
\item Assign length one if the reflected endpoints are consecutive in
more than half the rows. A unit arc receives at least $r-4d-8$ correct votes.
For a longer arc fix one internal grid position. At most $2d$ further rows
miss its mirror, so at least $r-6d-8$ votes have an intervening point.
\item When all component lengths of a reflected arc are known, vote their sum.
Assign a length on a strict majority. For an arc of length $l>1$,
at least $r-6d-8>r/2$ rows split it into shorter arcs by the preceding
argument. Induction on $l$ proves recovery. Incorrect mirrors cannot
form a majority.
\end{enumerate}
The lengths sum to $N$. Subtracting one from each gives the vacant counts.
This argument assumes the template proximity bounds. The accompanying
112 synthetic trials use fresh labels for inserted distances and do not
exercise every geometric coincidence. The procedure recovers discrete
positions only. It does not determine the radii.

\clearpage
\section{A conditional estimate for Fishburn's sum}\label{sec:I}

\noindent\textit{Status.} A separate finite calculation gives the candidate starting order
\[
                  n\ge 2^{935}\qquad\text{for}\qquad
                  \sum_p D_p\ge \binom n2 .
\]
It treats both parities. It supplies no numerical onset for equality classification or for the positive proportion in Section~\ref{sec:many}. The asymptotic arguments in this paper do not use this calculation. We give the reduction, its outstanding hypotheses and the arithmetic so that each can be assessed separately.

\subsection{What the reduction requires}

For a set of targets, count a loss of $j-1$ for each positive distance attained $j\ge1$ times at a pin. Unless specified otherwise, use all pins. Total loss on the full polygon is $n(n-1)-\sum_p D_p$. A group of $k$ targets costs at most $k(k-1)$, since each pair has at most two pins on its bisector. For a circular group we also use $k(n-1)/2$. Indeed, away from the centre each class has size at most two. There are $k(n-1)$ entries. If the centre is a pin, a strict supporting line there places all targets in an open semicircle. At its first target in angular order all $k-1$ chords have distinct lengths. The saving of $(k-1)/2$ there covers the excess $k/2-1$ at the centre.

Repeatedly take all remaining vertices on a circle containing at least $2^{-68}n$ remaining vertices. Write $R$ for the residue and $r=|R|$. At each pin, charge each positive distance to every group it meets except the last, with $R$ last. These charges exactly account for the additional loss on merging groups. The following are \emph{inputs} to the calculation. Their full finite geometric derivations are not proved in this appendix.

\begin{enumerate}
\item A circular group of size $k$ incurs at most $nk/6$ charges if $k<n/64$, and at most $2^{-20}nk$ otherwise.
\item The sum bound holds if fewer than $n/1000$ vertices lie off one circle. It also holds for two disjoint circular groups each larger than $n/3$ if the $s$ remaining points and the number $J_0$ of pin--distance classes meeting both groups satisfy $sn+2J_0\le n^2/25000$.
\item For $r\ge0.49n$, let $H$ consist of targets in $R$ having an equal-distance partner in $R$ at at least $r/128$ pins of $R$. If $h=|H|\ge n/4$, the loss with pins and targets both in $H$ is at most $9h^2/20+3h/4$. The partners used to select $H$ need not belong to $H$.
\end{enumerate}

\noindent The first and third inputs require quantitative forms of incidence and rigidity arguments. The second requires finite stability estimates. The parameter checks below cannot certify any of these geometric implications.

\clearpage
\subsection{Combining the three inputs}

Put $\epsilon=2^{-20}$, $c=1/6+1/64$, $a=r/n$ and $t=1-a$. Reserve $\epsilon n^2$ for all charges on groups of size at least $n/64$. Each smaller circular group, with charges included, costs at most $cnk$. If their total size is $xn$, the remaining circular groups cost at most $(t-x)^2n^2$ before charges. Convexity in $x\in[0,t]$ and the half bound give the normalized cost, excluding the reserve,
\[
                    \min\{t/2,\max(t^2,ct)\}.
\]

Suppose $a<0.49$ and the sum bound fails. Relative to the allowance $k(n-1)/2$ per group, the residue saves at least $r((n+1)/2-r)$. For $r\ge n/3$ this exceeds the reserve. Thus $r<n/3$. All groups of size at most $n/3$, now including the residue, save at least $nk/6$ each, with small-group charges included. Their total size $s$ is below $6\epsilon n$. There remain one or two large groups. In the latter case every class meeting both has been charged to the earlier one, so $sn+2J_0<8\epsilon n^2$. Input 2 applies in either case.

For $a\ge0.49$, first restrict pins to $R$. Let $S_0$ count entries with a partner and $L_0$ count loss, both on $R$. Removing targets outside $H$ decreases these counts by at most $2w$ and $w$, respectively, where $w=(r-h)r/128$. Indeed, a deleted entry with a partner can leave at most one newly solitary entry. For $h<n/4$ use $S_0\le rh+2w$, $L_0\le h(h-1)+w$ and $h/r\le25/49$. Otherwise use input 3 and bound the contribution at each of the $r-h$ other pins by $h$. With $u=h/r$ this gives
\begin{align*}
 S_0/r^2&\le u-u^2/10+(1-u)/64+3h/(2r^2),\\
 L_0/r^2&\le u-11u^2/20+(1-u)/128+3h/(4r^2).
\end{align*}
In both cases $S_0\le0.9r^2+3h/2$ and $L_0\le0.4555r^2+3h/4$.

Restore all pins. For targets in $R$, the number $S$ of entries with partners is at most $n^2 f+3n/2$, with $f=a-a^2/10$. There are at most $2r^2$ ordered equal pairs. Cauchy--Schwarz on the nonsingleton classes gives loss at most $2r^2 S/(2r^2+S)$. Its derivative in $S$ is at most one. Alternatively add $(n-r)r$ directly to $L_0$. Including circular groups and the reserve, normalized loss is at most $\epsilon+3/(2n)$ plus
\[
\begin{cases}
 2a^2 f/(2a^2+f)+\min(t/2,t^2),&0.49\le a\le0.775,\\
 0.4555a^2+at+\max(t^2,ct),&0.775\le a\le1 .
\end{cases}
\]
On intervals of width $10^{-4}$ take each increasing factor at the right endpoint and each decreasing factor at the left. Both bounds stay below $(n-1)/(2n)$ by more than $10^{-3}$, completing the conditional reduction.

\clearpage
\subsection{Reproducing the numerical estimate}

The separate calculation assigns the following exponents to the geometric steps. A table of size at least $2^E$ is required in each row. In the last two rows the table has at least $n/4$ entries along each axis, costing two powers of two.
\begin{center}
\begin{tabular}{@{}lcrr@{}}
\toprule
Step & Size & $E$ & Exponent for $n$\\
\midrule
Circular group below $n/64$ & $n$ & 928 & 928\\
Larger circular group & $n$ & 709 & 709\\
Three columns on a curve & $r$ & 917 & 919\\
Four columns and rigid motions & $h$ & 933 & 935\\
\bottomrule
\end{tabular}
\end{center}
The three-column estimates depend on bounds for families of maps of algebraic curves. In particular, the third row uses a sample count proportional to the actual degree of a component. Replacing that degree by an upper bound before counting samples would lose the cancellation used in this row.

\paragraph{The largest term.}
In the proposed four-column extraction, take four consecutive entries of a monotone matching, or the two ends and two interior entries of five consecutive entries. The endpoints identify the window. This gives four choices in total, with span coefficient $3+3\cdot4=15$. Assuming the underlying angle and span estimates, the normalized lower bound for their total weight is
\[
 L=4(0.19999)-165/P-30/Z,\qquad P=525,\quad Z=80.
\]
A pair $(b,m)$ prescribes a density and an average degree divided by $h$. For each integer $j$ put $C_j=\min_{(b,m)}\max\{b\binom j3,m\}$. In this minimum the two thresholds must come from the same pair. If every layer fails every pair, the proposed counting argument bounds the weight by
\[
 U=\sum_{i=3}^{Z-1}\sum_{j=3}^{P-1}
 \frac{2\binom{i-1}{2}}{PZ}
 \min\{Z,\max\{0,P(Z-i)-jZ\}\}\, C_j .
\]
The factor two accounts for orientation. The binomial factor counts three positive gaps with sum $i$. The truncated factor measures the width of the layer with integer span $j$. The rational calculation gives $U<0.108922$ and $L>0.110674$.

\paragraph{Scope of the computation.}
The accompanying \href{https://github.com/i89821493-sudo/erdos-982-fishburn-large-convex-polygons/blob/main/check_fishburn_935.py}{Python script} generates the pairs, compares the bounds and checks the interval estimates above. The central unresolved verification is whether the geometric extraction and motion estimates apply together with exactly these constants. The exponent $935$ is a candidate for independent review, not a certified cutoff.

\clearpage\markboth{References}{}\phantomsection\label{sec:refs}

\clearpage
\normalsize
\phantomsection\label{sec:closing}
\pdfbookmark[1]{Open problems and research disclosures}{closing}
\section*{Open problems and future directions}

It remains open in this manuscript whether the bounds in Section~\ref{sec:start}
hold for every strictly convex polygon. Fishburn's sum bound would imply
the single-vertex bound by averaging. A direct proof of the latter need only control one vertex.

\paragraph{A candidate threshold for Erd\H{o}s Problem 982.}
A separate calculation suggests the following candidate starting order for the
single-vertex bound of $\lfloor n/2\rfloor$ distinct positive distances:
\[
 N_* = 2\left\lceil\frac{73}{50}\,2^{365}\right\rceil
 \approx 2^{366.546}.
\]
For odd $n>N_*$, deleting one vertex leaves the target unchanged, and putting
it back cannot reduce the count at a surviving vertex.

This estimate is provisional. All 123 parameter comparisons pass in exact
arithmetic, conditional on geometric and counting estimates outside the proof
presented here. The checks do not establish those estimates. Appendix~\ref{sec:I} gives a separate conditional estimate of $2^{935}$ for Fishburn's sum alone.

\subsection*{Where progress has slowed}

We have stalled on the passage to arbitrary orders. Recent reductions of the
candidate threshold have been small. The interval below it remains far too
large for an order-by-order check. The central difficulty is to connect the
distance lists at different vertices of the \emph{same} polygon.

At a vertex $p$, partition the other vertices by their distance from $p$.
A class of size $k$ costs $k-1$ distinct distances relative to the maximum
$n-1$. To disprove the single-vertex statement, these losses would have to
be large at every vertex. A repeated pair $x,y$ forces $p$ onto the
perpendicular bisector of $xy$. All such lines must fit one convex configuration.
Counting the losses alone discards which pairs produced them. Keeping the
pairs restores the geometric constraints, but we have no argument showing
that those constraints must conflict at every remaining order.

We tried to recover that information in several ways. Deleting vertices can
preserve the target in odd order, but in even order it can lower it by one.
Angular order and crossing counts restrict which repetitions coexist locally.
We could not make the restrictions accumulate around the entire boundary.
The grid argument in this paper uses a limiting sequence and does not give
the required control on a single polygon of prescribed size.

\clearpage
\subsection*{Connections worth testing}

We also explored higher-dimensional lifts of squared distances, matrix rank,
tensor and information-theoretic descriptions of equalities, and topological
and rigidity arguments. A recurring difficulty was that a short description
of a configuration can still describe a genuine configuration. Even unique
recovery from a few specified coordinates would leave open whether the
recovered set could have too few distances at every vertex.

This distinction arose again in our work on a variant of
\href{https://www.erdosproblems.com/654}{Erd\H{o}s problem 654}, where each
positive-radius circle centered at a site contains at most three other sites.
One asks for a fixed proportional improvement over the elementary one-third
bound. Three targets at a common distance determine their center. This makes
reconstruction possible in situations where the desired improvement in
the distance count remains elusive. In the planar distinct-distances problem
(\href{https://www.erdosproblems.com/89}{Erd\H{o}s problem 89}), a different
loss occurs when distances seen from all sites are pooled. A long global list
need not be visible from any one site. Fishburn's sum retains the individual
counts and implies the single-vertex bound by averaging, but it asks for
more than one needs for problem 982.

We suspect that a tool relating repeated pairs across centers to their
simultaneous realization in the plane could help with several of these
questions. This is a research hypothesis. We know of no reduction that
would settle them together. We welcome approaches that bypass our estimates
entirely, as well as examples that pinpoint why a proposed intermediate
inequality fails.

\paragraph{A concrete test for a new method.}
Suppose $n=2m$ and every vertex sees at most $m-1$ distances. Each row
must then lose at least $m$ distances. If every distance occurred at most
twice, the $2m-1$ targets in that row would occupy at least $m$ classes.
Thus every row needs a class of size at least three. The question is how to
use these triples \emph{together}: each row center is the circumcenter of
three other vertices, and also appears as a target in every other row.
Can one use this double role and the cyclic order to show that some row
loses at most $m-1$ distances? This would settle the even case, and hence
the odd case as well. A bound on the dimension of the set of possible
realizations alone does not answer this question.

\clearpage
\section*{AI contribution statement}

The human contributors selected the questions, directed the research and organized
the manuscript. In particular, the project coordinator requested a comparison of the
direct approach to Erd\H{o}s problem 982 with the approach through Fishburn's sum,
asked whether the two arguments could be combined, and requested that the scope
of the results be distinguished from the question for all orders.

AI systems generated the proposed mathematical ideas, proof strategies, arguments
and manuscript text. The models used to develop, write and check the arguments were
GPT-6.3 Astra, GPT-6.2 Astra, GPT-6.2 SOL, Claude Opus 5.5 and Claude Fable 5.2.
The human contributors claim no credit for the mathematical discoveries or proofs.

\section*{Verification and limitations}

We have chosen to present the proofs in conventional mathematical form.
We have not formalized them in Lean. The calculations in Appendix~\ref{sec:E}
check the stated examples only. The \href{https://github.com/i89821493-sudo/erdos-982-fishburn-large-convex-polygons/blob/6414b82d1101dc383401440362c33764e9207593/finite-order-notes.zip}{finite-order supplement} provides numerical checks and synthetic tests for Appendices G and H. These do not certify the geometric arguments. The proposed proofs await independent expert
review. We welcome corrections, alternative arguments and independent formalization.

\section*{Acknowledgments}

We thank P.~Wu and Q.~Peng for their work on average pinned distances in the
rational plane~\cite{wp}. Their study of the sum of the distance counts over all
pins helped motivate our investigation of how that sum constrains individual
vertices in a convex polygon.

We thank Puniru for sharing
\href{https://github.com/Puniru01/erdos-982-note/tree/v1/05-Large-Orders-Working-Paper}{notes on large orders}.
The subdivision by supporting directions informed our separate threshold calculation.

We thank the human contributors Shirly Zhai, Ivy Liu, Xiangchen Liu, Nana,
David Ju and Yuntang Huang for coordinating and supporting this project.

\par\vfill
\begin{center}
{\small\scshape Pinned Distances Research Group\par}
\vspace{3pt}
{\footnotesize Manuscript and LaTeX source on GitHub\par}
{\footnotesize\url{https://github.com/i89821493-sudo/erdos-982-fishburn-large-convex-polygons}\par}
\end{center}
\end{document}